\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{tikz-cd}\usetikzlibrary{arrows.meta,calc}
\usepackage{xcolor}
\definecolor{paperlink}{cmyk}{0.98,0.13,0,0.43}
\usepackage[colorlinks=true,linktoc=page,hyperfootnotes=false,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{subsection}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.8em}}
\makeatother
\newcommand{\introprooftarget}{}
\newtheoremstyle{introprooflink}
  {\topsep}{\topsep}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ \hyperlink{\introprooftarget}{#2}}\thmnote{ {\normalfont(#3)}}}
\theoremstyle{introprooflink}
\newtheorem{introtheorem}{Theorem}[section]
\newtheorem{introcorollary}[introtheorem]{Corollary}
\theoremstyle{plain}

\newtheorem{theorem}{Theorem}[subsection]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}

\newcommand{\C}{\mathbf C}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\R}{\mathbf R}
\newcommand{\PP}{\mathbf P}
\newcommand{\Db}{D^{\mathrm b}}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\RHom}{\operatorname{RHom}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\HH}{\operatorname{HH}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\cO}{\mathcal O}
\newcommand{\cH}{\mathcal H}
\newcommand{\cB}{\mathcal B}
\newcommand{\cE}{\mathcal E}

\newcommand{\cS}{\mathcal S}
\newcommand{\wt}{\widetilde}
\DeclareMathOperator{\Tor}{Tor}

\DeclareMathOperator{\Bl}{Bl}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Supp}{Supp}

\hypersetup{
  pdftitle={Orthogonal blocks and the Fano property of minifolds},
  pdfauthor={Nuno Filipe Cardoso},
  pdfsubject={Exceptional collections, orthogonal blocks, and anticanonical positivity},
  pdfkeywords={minifold, exceptional collection, orthogonal blocks, Fano type, semiorthogonal decomposition}}

\title{Orthogonal blocks and the Fano property of minifolds}
\author{Nuno Filipe Cardoso}
\date{}

\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
Let \(X\) be a smooth projective variety of dimension \(n\) over \(\C\). We prove that \(X\) is Fano if \(\Db(X)\) admits a full exceptional collection of length \(n+1\). The proof uses slopes to show that positive canonical degree would shorten the filtration of a point to fewer factors than the local lower bound permits. In dimension \(n\ge2\), a full exceptional collection in \(n+1\) orthogonal blocks makes \(X\) of Fano type. First-order maps between consecutive factors give anticanonical sections whose ratios define a generically finite map and whose vanishing orders yield a klt boundary. Both theorems apply to arbitrary perfect complexes. If the full exceptional collection in \(n+1\) orthogonal blocks consists of shifts of coherent sheaves, then the anticanonical bundle is semiample and big. The only four-dimensional minifold is \(\PP^4\), and no positive-dimensional smooth compact ball quotient admits a full exceptional collection. Examples with \(n+1\) blocks show that anticanonical ampleness can fail. With \(n+2\) blocks the anticanonical class can fail to be pseudoeffective and collection length can be unbounded in fixed dimension.
\end{abstract}

\begingroup
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\section{Introduction}

An ample class on a smooth projective variety of dimension \(n\) has a nonzero power in every even degree from \(0\) to \(2n\). Thus the total rational Betti number is at least \(n+1\). A full exceptional collection has length equal to this total, by Hochschild homology (Proposition~\ref{prop:length}). Beilinson's collection \((\cO,\cO(1),\ldots,\cO(n))\) on \(\PP^n\) attains the lower bound \cite{Beilinson}.

\subsection{Collections of minimal length}

If a full exceptional collection has length \(n+1\), the rational Betti and Hodge numbers are those of \(\PP^n\). In positive dimension the Picard rank is one and the canonical class is numerically nonzero. Thus one of \(K_X\) and \(-K_X\) is ample \cite[Lemma~2.5]{GKMSmin}. Mumford's fake projective plane illustrates why the sign cannot be read from the rational Betti numbers alone. It has the same Betti numbers as \(\PP^2\), and its canonical bundle is ample \cite{Mumford}.

A conjecture of Bondal and Orlov, recorded by Galkin and Mellit \cite{GM}, predicts that a variety with a full exceptional collection of minimal length is rational and Fano, and that in even dimension it is projective space. Bondal proved strongness for collections of coherent sheaves of this length \cite[Theorem~9.3]{Bondal}, and Bondal and Polishchuk proved the Fano assertion for these collections \cite[Theorem~3.4]{BP}. Positselski showed that a full strong collection of this length consists of vector bundles up to a common shift \cite{Positselski}. Loginov and Orlov record the Fano implication for collections generating geometric helices and describe the Fano assertion in arbitrary dimension as open \cite[Theorem~2.11 and the discussion following Question~2.12]{LO}. We prove the Fano assertion for arbitrary objects.

\renewcommand{\introprooftarget}{proof:minifold}
\begin{introtheorem}\label{thm:minifold}
Let \(X\) be a smooth projective variety of dimension \(n\) over \(\C\). If \(\Db(X)\) admits a full exceptional collection of length \(n+1\), then \(X\) is Fano.
\end{introtheorem}

Following Galkin and Mellit \cite{GM}, we call a variety admitting such a collection a \emph{minifold}. Here Fano means that \(-K_X\) is ample. The Fano property was known in dimensions two and three by the classification of Galkin, Katzarkov, Mellit, and Shinder \cite[Theorem~1.1]{GKMSmin}. In dimension one the genus is zero by Proposition~\ref{prop:length}. The theorem gives a uniform proof for arbitrary objects in all dimensions. The rationality and even-dimensional classification assertions remain open in general.

\subsection{Orthogonal blocks}

A single step of a semiorthogonal decomposition can contain several exceptional objects if they are mutually orthogonal. An \emph{orthogonal block} is a nonempty exceptional collection whose distinct members \(E,E'\) satisfy \(\Hom(E,E'[p])=0\) for every \(p\in\Z\) and both orders of the pair. A collection is \emph{arranged in \(q\) orthogonal blocks} if it is the concatenation of \(q\) such blocks, consecutive in its given order. Between blocks we use the usual semiorthogonality. We write \(r\) for the total number of objects and \(q\) for the number of blocks. A minifold gives \(r=q=n+1\) by taking singleton blocks. The block theorems fix \(q=n+1\) and allow \(r\) to be larger.

Bondal studied full collections of coherent sheaves in \(n+1\) blocks and proved their strongness \cite[Theorem~9.5]{Bondal}. Karpov and Nogin developed the theory of three blocks on del Pezzo surfaces \cite{KN}. Every full collection arranged in blocks satisfies \(q\ge n+1\) by the local lower bound in Section~\ref{subsec:block-point}. At equality, the slope argument gives nonpositive canonical degree and already gives ampleness of \(-K_X\) in Picard rank one (Proposition~\ref{prop:block-slope}). The next theorem concerns the geometry in arbitrary Picard rank.

A smooth projective variety \(X\) is \emph{of Fano type} if there is an effective \(\Q\)-divisor \(\Gamma\) such that \((X,\Gamma)\) is Kawamata log terminal (klt) and \(-(K_X+\Gamma)\) is ample.

\renewcommand{\introprooftarget}{proof:block}
\begin{introtheorem}\label{thm:block}
Let \(X\) be a smooth projective variety of dimension \(n\ge2\) over \(\C\). If \(\Db(X)\) admits a full exceptional collection in \(n+1\) orthogonal blocks, then \(X\) is of Fano type. In particular, \(-K_X\) is big and \(K_X\cdot H^{n-1}<0\) for every ample divisor \(H\). If \(\rho(X)=1\), then \(X\) is Fano.
\end{introtheorem}

In particular \(X\) is rationally connected and is a Mori dream space \cite{Zhang,BCHM}.

\renewcommand{\introprooftarget}{proof:coherent-blocks}
\begin{introtheorem}\label{cor:coherent-blocks}
Under the hypotheses of Theorem~\ref{thm:block}, assume that each member of the collection is a shift of a coherent sheaf. Then \(-K_X\) is semiample and big. In particular, \(X\) is weak Fano.
\end{introtheorem}

Theorem~\ref{thm:coherent-tilting} extends Tomonaga's tilting bundle criterion \cite[Theorem~3.1]{Tomonaga} to coherent tilting sheaves. In Section~\ref{subsec:coherent-corollaries} we shift each member of the collection into degree zero and verify the global-dimension bound for the endomorphism algebra of their direct sum. In fixed dimension, Birkar's boundedness theorem then bounds both the varieties and the lengths of these full collections (Corollary~\ref{cor:bounded-blocks}).

We conjecture that the anticanonical bundle in Theorem~\ref{thm:block} is nef for arbitrary exceptional complexes (Conjecture~\ref{conj:complex-blocks}). Section~\ref{sec:examples} gives varieties with \(n+1\) blocks on which ampleness fails in every dimension \(n\ge2\). With \(n+2\) blocks, \(-K_X\) can fail to be pseudoeffective and the collection length can be unbounded with \(n\) fixed.

\subsection{Collection length and geometric consequences}

For any full exceptional collection of length \(r\) in dimension \(n\ge2\), Proposition~\ref{prop:length} gives
\[
 r\ge 2+(n-1)\rho(X).
\]
An independent divisor class contributes to every intermediate even Betti number by Hard Lefschetz. Picard rank two first becomes possible at length \(2n\).

\renewcommand{\introprooftarget}{proof:short}
\begin{introcorollary}\label{cor:short}
Let \(X\) be a smooth projective variety of dimension \(n\ge2\) over \(\C\). If \(\Db(X)\) admits a full exceptional collection of length \(r<2n\) in \(n+1\) orthogonal blocks, then \(X\) is Fano.
\end{introcorollary}

Galkin, Katzarkov, Mellit, and Shinder proved that \(\PP^4\) is the only Fano minifold of dimension four \cite[Theorem~1.1, (3)]{GKMSmin}. Theorem~\ref{thm:minifold} thus gives the following classification, also obtained by an arithmeticity argument in \cite[Corollary~1.6]{CardosoArithmeticity}.

\renewcommand{\introprooftarget}{proof:four-dimensional}
\begin{introcorollary}\label{cor:four-dimensional}
Every minifold of dimension four is isomorphic to \(\PP^4\).
\end{introcorollary}

Proposition~\ref{prop:length} also identifies the length of a full exceptional collection with the topological Euler characteristic. On a compact ball quotient, Hirzebruch proportionality relates it to the holomorphic Euler characteristic \(\chi(\cO_X)\).

\renewcommand{\introprooftarget}{proof:fake}
\begin{introcorollary}\label{cor:fake}
Let \(X\) be a smooth projective complex variety of dimension \(n\ge1\) with topological Euler characteristic \(\chi_{\mathrm{top}}(X)=n+1\). If \(\kappa(X)\ge0\), then \(\Db(X)\) admits no full exceptional collection.
\end{introcorollary}

\renewcommand{\introprooftarget}{proof:ball}
\begin{introcorollary}\label{cor:ball}
No smooth compact ball quotient of positive dimension admits a full exceptional collection.
\end{introcorollary}

\subsection{The filtration of a point}

On \(\PP^n\), the \(n\) independent linear forms cutting out a point give a Koszul resolution of its skyscraper sheaf with \(n+1\) terms. For a general smooth projective \(X\) with a full exceptional collection, the dual collection furnishes an analogous filtration of a skyscraper sheaf. At a general closed point its factors become direct sums of shifts of finite free modules over the regular local ring. The local lower bound requires at least \(n+1\) such factors, even when the residue field is only a direct summand of the filtered object. The filtration supplied by a minifold, or by \(n+1\) orthogonal blocks, attains this bound.

For Theorem~\ref{thm:minifold}, the cohomology sheaves of the exceptional objects and their duals give slope filtrations on the local factors. Adjacent morphisms preserve the weights. The top Koszul pairing detects the first unit, whose image on top Tor has weight equal to the canonical degree \(K_X\cdot H^{n-1}\) for the chosen ample divisor \(H\). Evaluation at the last factor vanishes on positive weights. If the canonical degree is positive, these facts let us shorten the filtration to \(n\) factors while retaining the residue field as a direct summand. The local lower bound gives the contradiction.

For Theorem~\ref{thm:block}, we retain the linear terms of the adjacent morphisms. They induce exterior contractions on the Tor groups of the point. The product of all \(n\) linear terms between the endpoint maps is evaluation on the top exterior powers of the tangent and cotangent spaces. The cohomology maps in this identity form a quiver, and traces around its cycles give sections of powers of \(-K_X\). Bases adapted to valuation rings give a strict bound on their common orders of vanishing. Bases adapted to a composition series show that their ratios give a generically finite map. These give a klt anticanonical boundary and bigness.

\medskip
\noindent\emph{Conventions.} We work over \(\C\), and smooth projective varieties are connected. We write \(\Db(X)\) for the bounded derived category of coherent sheaves. For smooth \(X\) it is identified with \(\Perf(X)\), the category of perfect complexes. We use divisor notation for line bundles and write \(\omega_X\) for the canonical line bundle when used as an input to a functor. We write \(\rho(X)\) for the rank of divisors modulo numerical equivalence.
\section{The Fano property of minifolds}\label{sec:minifold}

The proof of Theorem~\ref{thm:minifold} applies the semiorthogonal decomposition to a skyscraper sheaf. Near a sufficiently general closed point, the factors of its filtration are finite direct sums of shifts of free modules. Positive canonical degree allows us to remove one factor while retaining the residue field as a direct summand. This contradicts the local lower bound on the number of factors.

In Sections~\ref{subsec:point}--\ref{subsec:fano-proof}, let \(X\) be a smooth projective variety of dimension \(n>0\) over \(\C\) with a full exceptional collection \((E_0,\ldots,E_n)\). The shortening lemma applies in any triangulated category.

\subsection{The filtration associated with the semiorthogonal decomposition}\label{subsec:point}

Write \(\Hom^p(E,F)=\Hom_{\Db(X)}(E,F[p])\). An object \(E\) is \emph{exceptional} if \(\Hom(E,E)=\C\,\mathrm{id}_E\) and \(\Hom^p(E,E)=0\) for \(p\ne0\). An \emph{exceptional collection} is an ordered sequence of exceptional objects such that \(\Hom^p(E_j,E_i)=0\) for \(j>i\) and every \(p\). It is \emph{full} if its members generate \(\Db(X)\) under finite sums, shifts, cones, and direct summands. It is \emph{strong} if \(\Hom^p(E_i,E_j)=0\) for \(p\ne0\) and all \(i,j\).

\subsubsection*{Exceptional components and their adjoints}

The global complex \(\RHom(E,F)\) belongs to the bounded derived category \(\Db(\C)\) of finite-dimensional vector spaces. We use cohomological shifts, so \(\cH^a(E[r])=\cH^{a+r}(E)\). The notation \(E^\vee\) denotes the internal derived dual for an object on \(X\), and the vector-space dual for an object in \(\Db(\C)\). Tensor products and pullbacks of derived objects are derived unless stated otherwise.

For an exceptional object \(E\), the functor
\[
 J:\Db(\C)\longrightarrow\Db(X),\qquad V\longmapsto E\otimes_\C V,
\]
is fully faithful by \(\RHom(E,E)\simeq\C[0]\). Its image is the subcategory \(\langle E\rangle\) generated by \(E\). Tensor--Hom adjunction and vector-space duality give
\[
 J^*(F)=\RHom(F,E)^\vee,\qquad
 J^!(F)=\RHom(E,F),\qquad J^*\dashv J\dashv J^!.
\]
The first adjunction gives the unit \(F\to J(J^*F)\), and the second gives evaluation \(J(J^!F)\to F\).

\subsubsection*{The dual objects}

A \emph{semiorthogonal decomposition} \(\Db(X)=\langle\mathcal A_0,\ldots,\mathcal A_n\rangle\) consists of full triangulated subcategories with \(\Hom^p(B,A)=0\) for \(A\in\mathcal A_i\), \(B\in\mathcal A_j\), \(j>i\), and every \(p\), such that each object has a filtration with factors in these subcategories. A component is \emph{admissible} if its inclusion has both adjoints. A full exceptional collection gives such a decomposition, with admissible components \(\mathcal A_i=\langle E_i\rangle\) \cite{BK}.

To extract the \(i\)-th factor of the filtration, we use an object \(R_i\) satisfying
\begin{equation}\label{eq:dual}
 \RHom(R_i,E_j)\simeq
 \begin{cases}\C[0],&i=j,\\0,&i\ne j.\end{cases}
\end{equation}
Let \(\jmath_i\) denote the inclusion of \(\mathcal A_{>i}=\langle E_{i+1},\ldots,E_n\rangle\), and put \(B_i=\jmath_i\jmath_i^*E_i\), where \(\jmath_i^*\) is its left adjoint. Define \(R_i\) by the triangle
\[
 R_i\longrightarrow E_i\longrightarrow B_i\longrightarrow R_i[1].
\]
This is the shifted-cone convention for right mutation through \(\mathcal A_{>i}\) \cite{BK}. For \(j>i\) the unit \(E_i\to B_i\) induces an isomorphism \(\RHom(B_i,E_j)\simeq\RHom(E_i,E_j)\). For \(j\le i\) the term \(\RHom(B_i,E_j)\) vanishes by semiorthogonality. Applying \(\RHom(-,E_j)\) to the triangle proves \eqref{eq:dual}.

\subsubsection*{The filtration of an object}

\begin{lemma}\label{lem:point-tower}
Every \(F\in\Db(X)\) has a functorial filtration by distinguished triangles
\[
\begin{tikzpicture}[
  x=1cm,y=1cm,
  every node/.style={inner sep=2pt,outer sep=0pt},
  arr/.style={-{Latex[length=3.3pt,width=3.3pt]},line width=.4pt},
  conn/.style={arr,dash pattern=on 2pt off 2pt}]
\node (tnp) at (0,0) {$T_{n+1}(F)$};
\node (tn) at (2.15,0) {$T_n(F)$};
\node (tnm) at (4.30,0) {$T_{n-1}(F)$};
\node (dots) at (6.15,0) {$\cdots$};
\node (t1) at (8.00,0) {$T_1(F)$};
\node (t0) at (10.15,0) {$T_0(F)$};
\node[anchor=east,inner sep=0pt] at ([xshift=-1pt]tnp.west) {$0={}$};
\node[anchor=west,inner sep=0pt] at ([xshift=1pt]t0.east) {${}=F$};
\node (pn) at (1.075,-1.13) {$P_n(F)$};
\node (pnm) at (3.225,-1.13) {$P_{n-1}(F)$};
\node (p0) at (9.075,-1.13) {$P_0(F)$};
\draw[arr] (tnp) -- (tn);
\draw[arr] (tn) -- (tnm);
\draw[arr] (tnm) -- (dots);
\draw[arr] (dots) -- (t1);
\draw[arr] (t1) -- (t0);
\draw[arr] (tn) -- (pn);
\draw[conn] (pn) -- (tnp);
\draw[arr] (tnm) -- (pnm);
\draw[conn] (pnm) -- (tn);
\draw[arr] (t0) -- (p0);
\draw[conn] (p0) -- (t1);
\end{tikzpicture}
\]
The dashed arrows denote morphisms of degree one. The factors satisfy
\begin{equation}\label{eq:layers}
 P_i(F)\simeq E_i\otimes_\C\RHom(R_i,F),\qquad 0\le i\le n.
\end{equation}
The map \(F\to P_0(F)\) and the composite \(P_n(F)\simeq T_n(F)\to F\) are, respectively, the adjunction unit and the evaluation
\[
 F\longrightarrow E_0\otimes_\C\RHom(F,E_0)^\vee,
 \qquad E_n\otimes_\C\RHom(E_n,F)\longrightarrow F.
\]
The first and last dual objects are
\begin{equation}\label{eq:endpoints}
 R_0\simeq E_0\otimes K_X^{-1}[-n],\qquad R_n=E_n.
\end{equation}
\end{lemma}

\begin{proof}
Put \(T_0(F)=F\). From \(T_i(F)\in\mathcal A_{\ge i}=\langle E_i,\ldots,E_n\rangle\), the left adjoint for the inclusion of \(\mathcal A_i\) gives a triangle
\[
 T_{i+1}(F)\longrightarrow T_i(F)\longrightarrow
 P_i(F)=E_i\otimes_\C\RHom(T_i(F),E_i)^\vee
 \longrightarrow T_{i+1}(F)[1].
\]
By adjunction the unit induces an isomorphism
\(\RHom(P_i(F),E_i)\xrightarrow{\sim}\RHom(T_i(F),E_i)\).
The triangle therefore gives \(\RHom(T_{i+1}(F),E_i)=0\). Inside \(\mathcal A_{\ge i}\), this is the condition for belonging to \(\mathcal A_{>i}\), the left orthogonal to \(\mathcal A_i\). At \(i=n\) the unit is an isomorphism, so \(T_{n+1}(F)=0\) and \(T_n(F)\simeq P_n(F)\).

A morphism \(F\to F'\) induces maps of the triangles inductively. Given \(T_i(F)\to T_i(F')\), naturality of the unit supplies \(P_i(F)\to P_i(F')\), and the axiom for morphisms of triangles supplies a map \(T_{i+1}(F)\to T_{i+1}(F')\). Two choices have the same composite to \(T_i(F')\), so their difference factors through \(P_i(F')[-1]\) by exactness of \(\Hom(T_{i+1}(F),-)\). Semiorthogonality gives \(\Hom(T_{i+1}(F),P_i(F')[-1])=0\). This uniqueness gives functoriality and compatibility with shifts \cite[Definition~2.2 and Lemmas~2.3, 2.5]{KuzBC}.

Write \(P_i(F)=E_i\otimes_\C V_i(F)\) and apply \(H_i=\RHom(R_i,-)\) to the filtration. By \eqref{eq:dual}, \(H_i(P_j(F))=0\) for \(j<i\), so \(T_i(F)\to F\) induces an isomorphism on \(H_i\). Also \(H_i(T_{i+1}(F))=0\), since \(T_{i+1}(F)\) belongs to the subcategory generated by the \(E_j\) with \(j>i\). Thus the \(i\)-th triangle gives the second isomorphism in
\[
 H_i(F)\xleftarrow{\sim} H_i(T_i(F))\xrightarrow{\sim}H_i(P_i(F))
 \simeq \RHom(R_i,E_i)\otimes_\C V_i(F)\simeq V_i(F).
\]
This proves \eqref{eq:layers}.

The map \(F\to P_0(F)\) is the unit by construction. Applying \(\RHom(E_n,-)\) to \(T_n(F)\to F\) gives an isomorphism, since \(\RHom(E_n,P_j(F))=0\) for \(j<n\). With the resulting identification of the coefficient of \(P_n(F)\) with \(\RHom(E_n,F)\), the map \(P_n(F)\to F\) is the evaluation counit. The Serre functor \(S_X=-\otimes K_X[n]\) gives \(\RHom(S_X^{-1}E_0,F)\simeq\RHom(F,E_0)^\vee\). Since \(R_0\) represents the same coefficient functor by \eqref{eq:layers}, it is isomorphic to \(S_X^{-1}E_0\). The identity \(R_n=E_n\) follows from \(\mathcal A_{>n}=0\).
\end{proof}

\subsubsection*{Morphisms between consecutive factors}

Write \(\delta_i(F):P_i(F)\to P_{i+1}(F)[1]\) for the composite through \(T_{i+1}(F)[1]\). To control its weights after localization, we express it by global morphisms.

\begin{lemma}[Global morphisms between consecutive factors]\label{lem:global-coefficients}
For each \(0\le i<n\), a tensor independent of \(F\) in
\[
 \bigoplus_{p+q=1}\Hom^p(E_i,E_{i+1})\otimes_\C\Hom^q(R_{i+1},R_i)
\]
induces \(\delta_i(F)\) for every \(F\). A homogeneous term \(f\otimes g\) acts by \(f\) on the first factor and by precomposition with \(g\) on the coefficient complex, with the graded tensor signs.
\end{lemma}

\begin{proof}
The identity of \(R_i\) supplies a map \(E_i\to P_i(R_i)\). Composing with \(\delta_i(R_i)\) gives
\[
 E_i\longrightarrow E_{i+1}\otimes_\C\RHom(R_{i+1},R_i)[1].
\]
By tensor--Hom adjunction the space of such maps is
\[
 H^0\bigl(\RHom(E_i,E_{i+1})\otimes_\C\RHom(R_{i+1},R_i)[1]\bigr).
\]
Künneth gives the direct sum in the statement, with \(p+q=1\) because of the shift.

For \(z\in\Hom^r(R_i,F)\), naturality for \(z:R_i\to F[r]\) gives the square
\[
\begin{tikzcd}[column sep=3.6em,row sep=2.0em]
P_i(R_i)\arrow[r,"\delta_i(R_i)"]\arrow[d,"P_i(z)"']
 &P_{i+1}(R_i)[1]\arrow[d,"{P_{i+1}(z)[1]}"]\\
P_i(F[r])\arrow[r,"{\delta_i(F[r])}"']&P_{i+1}(F[r])[1].
\end{tikzcd}
\]
The left arrow takes the identity coefficient to \(z\). A term \(f\otimes g\) then gives the coefficient \(z[q]\circ g:R_{i+1}\to F[r+q]\). Shifting back by \([-r]\) gives the corresponding map on the first factor
\[
 f[-r]:E_i[-r]\longrightarrow E_{i+1}[p-r]
       =E_{i+1}[-(r+q)][1],
\]
with the graded tensor signs. To check equality on \(P_i(F)\), choose a basis of each \(\Hom^r(R_i,F)\). The associated maps \(E_i[-r]\to P_i(F)\) identify \(P_i(F)\) with the direct sum of these copies of \(E_i[-r]\), since the coefficient complex splits over \(\C\). The action on the homogeneous coefficients therefore determines \(\delta_i(F)\).
\end{proof}

For a closed point \(x\), let \(\iota_x:\{x\}\hookrightarrow X\) be the inclusion and \(k_x=\iota_{x*}\C\) its skyscraper sheaf. Derived adjunction identifies \(\RHom(R_i,k_x)\) with \(\RHom_\C(\mathbf L\iota_x^*R_i,\C)\). Hence
\[
 P_i(k_x)\simeq E_i\otimes_\C(\mathbf L\iota_x^*R_i)^\vee.
\]
The first factor is an object on \(X\), and the second is a vector-space complex at the fixed point \(x\). In this formula \(f\otimes g\) acts by \(f\) and by the dual of the derived fiber of \(g\).

\subsection{Shortening a filtration}\label{subsec:shortening}

In the application in Section~\ref{subsec:slope}, the next lemma combines the positive-weight part of one factor with the nonpositive quotient of its successor. The adjacent vanishings make these new factors direct sums. The endpoint vanishings retain the original object as a direct summand.

Fix \(r\ge2\) and a filtration of an object \(T\) by distinguished triangles in a triangulated category \(\mathcal T\).
\[
\begin{tikzpicture}[
  x=1cm,y=1cm,
  every node/.style={inner sep=2pt,outer sep=0pt},
  arr/.style={-{Latex[length=3.3pt,width=3.3pt]},line width=.4pt},
  conn/.style={arr,dash pattern=on 2pt off 2pt}]
\node (tr) at (0,0) {$T_r$};
\node (trm) at (2.5,0) {$T_{r-1}$};
\node (trmm) at (5.0,0) {$T_{r-2}$};
\node (dots) at (6.6,0) {$\cdots$};
\node (t1) at (8.2,0) {$T_1$};
\node (t0) at (10.7,0) {$T_0$};
\node[anchor=west,inner sep=0pt] at ([xshift=1pt]t0.east) {${}=T$};
\node[anchor=east,inner sep=0pt] at ([xshift=-1pt]tr.west) {$0={}$};
\node (prm) at (1.25,-1.1) {$P_{r-1}$};
\node (prmm) at (3.75,-1.1) {$P_{r-2}$};
\node (p0) at (9.45,-1.1) {$P_0$};
\draw[arr] (tr) -- node[above=3pt] {$\scriptstyle a_{r-1}$} (trm);
\draw[arr] (trm) -- node[above=3pt] {$\scriptstyle a_{r-2}$} (trmm);
\draw[arr] (trmm) -- (dots);
\draw[arr] (dots) -- (t1);
\draw[arr] (t1) -- node[above=3pt] {$\scriptstyle a_0$} (t0);
\draw[arr] (trm) -- node[pos=.62,right=6pt,inner sep=1pt] {$\scriptstyle b_{r-1}$} (prm);
\draw[conn] (prm) -- node[pos=.38,left=6pt,inner sep=1pt] {$\scriptstyle c_{r-1}$} (tr);
\draw[arr] (trmm) -- node[pos=.62,right=6pt,inner sep=1pt] {$\scriptstyle b_{r-2}$} (prmm);
\draw[conn] (prmm) -- node[midway,right=6pt,inner sep=1pt] {$\scriptstyle c_{r-2}$} (trm);
\draw[arr] (t0) -- node[pos=.62,right=6pt,inner sep=1pt] {$\scriptstyle b_0$} (p0);
\draw[conn] (p0) -- node[pos=.38,left=6pt,inner sep=1pt] {$\scriptstyle c_0$} (t1);
\end{tikzpicture}
\]
The dashed arrows have degree one. Write \(\delta_i=b_{i+1}[1]c_i:P_i\to P_{i+1}[1]\) for \(0\le i\le r-2\). For each \(0\le i\le r-1\), suppose that a distinguished triangle
\[
 P_i^+\xrightarrow{\epsilon_i}P_i\xrightarrow{\pi_i}P_i^-
 \longrightarrow P_i^+[1]
\]
is given. Since \(T_r=0\), the map \(b_{r-1}:T_{r-1}\to P_{r-1}\) is an isomorphism. Let \(\lambda:P_{r-1}^+\to T\) be the composite through \(P_{r-1}\simeq T_{r-1}\).

\begin{lemma}[Shortening]\label{lem:shortening}
Suppose that the composites
\begin{equation}\label{eq:cross}
 P_i^+\xrightarrow{\epsilon_i}P_i\xrightarrow{\delta_i}P_{i+1}[1]
 \xrightarrow{\pi_{i+1}[1]}P_{i+1}^-[1]
\end{equation}
vanish for \(0\le i\le r-2\), and that \(\pi_0b_0:T\to P_0^-\) and \(\lambda:P_{r-1}^+\to T\) vanish. Then \(T\) is a direct summand of an object admitting a filtration with \(r-1\) factors \(P_i^+\oplus P_{i+1}^-\), \(0\le i\le r-2\).
\end{lemma}

\begin{proof}
For \(0\le i\le r-1\), choose the cone shifted by \([-1]\)
\[
 U_i=\operatorname{Cone}(\pi_i b_i:T_i\to P_i^-)[-1],
\]
with its triangle \(U_i\to T_i\xrightarrow{\pi_i b_i}P_i^-\to U_i[1]\).
Apply the octahedral axiom to \(T_i\xrightarrow{b_i}P_i\xrightarrow{\pi_i}P_i^-\).
The cones of these two maps are \(T_{i+1}[1]\) and \(P_i^+[1]\), respectively. After shifting, the resulting triangle fits into a morphism of distinguished triangles
\[
\begin{tikzcd}[column sep=1.65em,row sep=1.7em]
T_{i+1}\arrow[r]\arrow[d,equal]&U_i\arrow[r]\arrow[d]&P_i^+\arrow[r,"c_i\epsilon_i"]\arrow[d,"\epsilon_i"]&T_{i+1}[1]\arrow[d,equal]\\
T_{i+1}\arrow[r,"a_i"']&T_i\arrow[r,"b_i"']&P_i\arrow[r,"c_i"']&T_{i+1}[1].
\end{tikzcd}
\]
The top triangle expresses \(U_i\) as an extension of \(P_i^+\) by \(T_{i+1}\). The diagram also specifies the map \(T_{i+1}\to U_i\) and its compatibility with \(T_{i+1}\to T_i\). Thus the original filtration morphisms determine the maps to the new filtration.

For \(0\le i\le r-2\), define \(u_i:U_{i+1}\to U_i\) to be the composite
\(U_{i+1}\to T_{i+1}\to U_i\), and set \(Q_i=\operatorname{Cone}(u_i)\).
The cones of the two maps in this composite are \(P_{i+1}^-\) and \(P_i^+\). A second application of the octahedral axiom therefore gives
\[
 P_{i+1}^-\longrightarrow Q_i\longrightarrow P_i^+
 \xrightarrow{\gamma_i}P_{i+1}^-[1].
\]
Using the preceding diagram, its connecting map is, up to sign,
\[
 \gamma_i=\pi_{i+1}[1]b_{i+1}[1]c_i\epsilon_i
          =\pi_{i+1}[1]\delta_i\epsilon_i.
\]
It vanishes by \eqref{eq:cross}, so this triangle splits and
\(Q_i\simeq P_i^+\oplus P_{i+1}^-\). No canonical splitting is needed.

We next construct the shorter filtration. For \(0\le i\le r-1\), let
\[
 M_i=\operatorname{Cone}(U_{r-1}\longrightarrow U_i),
\]
where the arrow is the composite of the \(u_j\), and is the identity for \(i=r-1\). Thus \(M_{r-1}=0\). The octahedral axiom for
\(U_{r-1}\to U_{i+1}\xrightarrow{u_i}U_i\) gives triangles
\[
 M_{i+1}\longrightarrow M_i\longrightarrow Q_i\longrightarrow M_{i+1}[1]
 \qquad(0\le i\le r-2).
\]
Consequently \(M=M_0\) has a filtration with the asserted \(r-1\) factors.

It remains to construct the retraction. Put \(U=U_0\). The defining triangle for \(U\) is
\[
 U\xrightarrow{j}T\xrightarrow{\pi_0b_0}P_0^-\longrightarrow U[1].
\]
Applying \(\Hom(T,-)\) gives the exact sequence
\[
 \Hom(T,U)\xrightarrow{j\circ-}\Hom(T,T)
 \xrightarrow{(\pi_0b_0)\circ-}\Hom(T,P_0^-).
\]
Since \(\pi_0b_0=0\), the identity of \(T\) lifts to \(s:T\to U\) with \(js=\mathrm{id}_{T}\).

At the other end, the first diagram and \(T_r=0\) identify \(U_{r-1}\) with \(P_{r-1}^+\). Let \(e:P_{r-1}^+\to U\) be this identification followed by the composite \(U_{r-1}\to\cdots\to U\). The definition of \(M\) gives a triangle
\[
 P_{r-1}^+\xrightarrow{e}U\xrightarrow{q}M\longrightarrow P_{r-1}^+[1].
\]
For each \(i\), the first diagram gives \((U_i\to T_i)u_i=a_i(U_{i+1}\to T_{i+1})\). Composing these identities identifies \(je\) with the specified endpoint map \(\lambda\), so \(je=0\). Applying \(\Hom(-,T)\) gives the exact sequence
\[
 \Hom(M,T)\xrightarrow{-\circ q}\Hom(U,T)
 \xrightarrow{-\circ e}\Hom(P_{r-1}^+,T).
\]
Thus \(j\) lifts to \(h:M\to T\) with \(hq=j\). The composite
\[
 T\xrightarrow{qs}M\xrightarrow{h}T
 \quad\text{satisfies}\quad hqs=js=\mathrm{id}_{T},
\]
which proves that \(T\) is a direct summand of \(M\).
\end{proof}

We use the following local form of Rouquier's bound \cite[Lemma~7.13 and Proposition~7.14]{Rouquier}. Its direct-summand hypothesis is the one needed after shortening.

\begin{lemma}[Local lower bound]\label{lem:local-lower-bound}
Let \(A\) be a regular local ring of dimension \(n\) with residue field \(k\). If an object of \(\Db(A)\) has \(k\) as a direct summand and admits a filtration with \(r\) factors that are finite direct sums of shifts of \(A\), then \(r\ge n+1\). Here \(\Db(A)\) is the bounded derived category of finitely generated \(A\)-modules.
\end{lemma}

\begin{proof}
A morphism is a \emph{ghost} if it induces zero on cohomology. A ghost out of a finite direct sum of shifts of \(A\) vanishes. We show by induction that \(r\) successive ghosts out of an object \(M\) with such a filtration of length \(r\) compose to zero. For \(r>1\), write its first triangle as \(M'\to M\to P\to M'[1]\), with \(M'\) filtered in \(r-1\) steps and \(P\) a finite direct sum of shifts of \(A\). Precomposing the first ghost with \(M'\to M\) still gives a ghost, so by induction the composite of the first \(r-1\) ghosts is zero on \(M'\). Exactness makes this composite factor through \(P\), and composition with the last ghost kills the map from \(P\).

For \(n>0\), choose a regular system of parameters. The exterior contractions by the dual basis on the Koszul resolution anticommute with its differential, which is a linear combination of those contractions. They give maps \(k\to k[1]\to\cdots\to k[n]\), each a ghost because its source and target have cohomology in different degrees. After augmentation the composite takes the top basis wedge to a unit in \(k\). The dual Koszul complex with coefficients in \(k\) has zero differential, so the composite is nonzero. If \(k\) is a summand of \(M\), precomposing the first ghost with the retraction \(M\to k\) leaves the composite nonzero. Thus \(r>n\). When \(n=0\), the summand \(k\ne0\) requires at least one factor.
\end{proof}

\subsection{Slope filtrations and the endpoint maps}\label{subsec:slope}

\subsubsection*{Slopes and localization}

Fix an ample divisor \(H\), and put \(\kappa=K_X\cdot H^{n-1}\). For a torsion-free sheaf \(\mathcal F\) of positive rank, write
\[
 \mu_H(\mathcal F)=\frac{c_1(\mathcal F)\cdot H^{n-1}}{\rk(\mathcal F)}.
\]
A sheaf is slope-semistable if every subsheaf of smaller positive rank has slope at most its own. The Harder--Narasimhan filtration has torsion-free slope-semistable quotients of strictly decreasing slopes. Write \(W^{\ge t}\mathcal F\) for the largest term whose successive quotients have slopes at least \(t\), and define \(W^{>t}\mathcal F\) by a strict inequality. A morphism from a semistable sheaf of larger slope to one of smaller slope vanishes. Applying this to successive quotients shows that the composite from \(W^{\ge t}\mathcal F\) to \(\mathcal G/W^{\ge t}\mathcal G\) of any morphism \(\mathcal F\to\mathcal G\) is zero. Tensoring with a line bundle translates all slopes by its degree against \(H^{n-1}\) \cite[Sections~1.3 and~1.6]{HL}.

Apply these filtrations to the torsion-free quotients of the cohomology sheaves of \(E_i,R_i\). On a common dense open set the torsion subsheaves vanish and every filtration term and quotient is locally free. Choose a closed point \(x\) in this open set. Then \(A=\cO_{X,x}\) is regular of dimension \(n\), with maximal ideal \(\mathfrak m=\mathfrak m_x\) and residue field \(k=\C\).

Taking the stalk of the filtration of \(k_x\) gives a filtration of \(k\) in \(\Db(A)\). The stalk is exact, and the derived fiber of a complex \(F\) on \(X\) is \(F_x\otimes_A^{\mathbf L}k\). For a locally free sheaf \(\mathcal F\) we write \(\mathcal F_x\) for its stalk and \(\mathcal F|_x=\mathcal F_x\otimes_A k\) for its fiber. To split the stalks of \(E_i\) and \(R_i\), use the identity
\[
 \Hom_{\Db(A)}(P[-a],M)=\Hom_A(P,H^a(M))
\]
for projective modules \(P\). When the cohomology modules of \(M\) are projective, lifting their identities gives a quasi-isomorphism \(\bigoplus_a H^a(M)[-a]\to M\). The same identity shows that a degree-\(p\) map between split complexes is determined by its cohomology maps from degree \(a\) to degree \(a+p\).

Use the split stalk of \(E_i\) and reduce the split stalk of \(R_i\) to its fiber. The formula for \(P_i(k_x)\) in Section~\ref{subsec:point} then represents its stalk by
\[
 L_i=\left(\bigoplus_a\cH^a(E_i)_x[-a]\right)\otimes_\C
       \left(\bigoplus_b\cH^b(R_i)|_x[-b]\right)^\vee
\]
which has finite free \(A\)-terms and zero differential. We use these representatives for the factors of the localized filtration of \(k\).

\subsubsection*{Weights on the factors}

The global slope filtrations induce filtrations on the stalks and fibers. Call the slopes of their successive quotients their \emph{weights}. For a filtered \(A\)-module \(U\) and a filtered vector space \(V\) over \(\C\), use the filtrations
\[
\begin{aligned}
 W^{\ge t}(V^\vee)&=\{\phi\in V^\vee:\phi(W^{>-t}V)=0\},\\
 W^{\ge t}(U\otimes_\C V)&=\sum_{\lambda+\mu\ge t}
       \operatorname{im}\bigl(W^{\ge\lambda}U\otimes_\C W^{\ge\mu}V
                         \longrightarrow U\otimes_\C V\bigr).
\end{aligned}
\]
The sum may be taken over the finitely many weights. The dual negates weights and the tensor product adds them. Thus a tensor from weights \(\lambda,\mu\) of \(\cH^a(E_i),\cH^b(R_i)\) has weight \(\lambda-\mu\) in cohomological degree \(a-b\) of \(L_i\). The filtrations have free quotients at \(x\), so adapted bases give free terms and quotients in the induced filtration on \(L_i\).

Set \(L_i^+=W^{>0}L_i\) and \(L_i^-=L_i/L_i^+\). These are complexes of finite free modules with zero differential. The degreewise exact sequence
\[
 0\longrightarrow L_i^+\longrightarrow L_i\longrightarrow L_i^-\longrightarrow 0
\]
gives the auxiliary triangle of Lemma~\ref{lem:shortening}.

\subsubsection*{The shortening conditions}

The first map of the filtration has source \(k\). The top Koszul pairing detects such maps into the split free factors and computes the image of the adjunction unit.

\begin{lemma}[Top Koszul pairing]\label{lem:koszul-fiber}
Put \(\omega_x=\det_k(\mathfrak m/\mathfrak m^2)=K_X|_x\). Let \(G\) be a bounded complex of finite free \(A\)-modules with zero differential, and put \(V=G\otimes_A k\) and \(U=\RHom_A(k,G)\), regarded as a complex over \(k\). Applying \(H^{-n}\) of derived reduction gives an isomorphism
\[
 \Hom_{\Db(A)}(k,G)\xrightarrow{\ \sim\ }\Hom_k(\omega_x,V^{-n}).
\]
In each degree \(a+n\) this identifies \(H^{a+n}(U)\) with \(V^a\otimes_k\omega_x^\vee\). The map \(k\to G\otimes_k U^\vee\) corresponding to \(\mathrm{id}_U\) induces on top Tor the graded coevaluation
\[
 \omega_x\longrightarrow \omega_x\otimes_k(V\otimes_k V^\vee)^0
\]
up to a common sign fixed by the tensor convention.
\end{lemma}

\begin{proof}
The dual of a Koszul resolution on regular parameters has cohomology only in degree \(n\), where it is \(\omega_x^\vee\). For a finite free \(A\)-module \(Q\), a map \(k\to Q[n]\) is represented by a map from the top Koszul term to \(Q\). The image of the previous differential in the dual complex is \(\mathfrak m\) times the last term, so the class is its reduction modulo \(\mathfrak m\). This is precisely the map \(\Tor_n^A(k,k)=\omega_x\to Q\otimes_A k\). For a term \(G^a[-a]\) of \(G\) only the Ext group in degree \(n\) contributes, in degree \(a+n\) of \(U\). This proves the stated isomorphisms, naturally in \(G\).

The tensor--Hom isomorphism sends the unit to the tensor for \(\mathrm{id}_U\). Each basis vector of \(V^a\otimes\omega_x^\vee\) is paired with its own dual. In the usual tensor--Hom convention the corresponding top Koszul component has sign \((-1)^{n(a+n)}\), since the input has degree \(-n\) and the dual coefficient has degree \(-a-n\). Moving the determinant line in degree \(-n\) to the left of \(V^a\) introduces \((-1)^{na}\). The resulting common sign is \((-1)^n\).
\end{proof}

\begin{proposition}\label{prop:local-vanishings}
If \(\kappa>0\), the localized filtration of \(k\) and the triangles \(L_i^+\to L_i\to L_i^-\to L_i^+[1]\) satisfy the hypotheses of Lemma~\ref{lem:shortening}.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:global-coefficients}, an adjacent morphism on the split factors is a sum of tensors of cohomology maps on stalks and duals of cohomology maps on fibers. The global cohomology maps preserve the slope filtrations on the torsion-free quotients. The induced maps on stalks and fibers preserve the filtration terms, since their inclusions have locally free quotients at \(x\). The dual maps preserve the annihilators defining the dual filtrations, and the tensor maps preserve each term of the sum defining the tensor filtration. Thus the adjacent map sends \(L_i^+\) into \(L_{i+1}^+[1]\), giving the vanishing in \eqref{eq:cross}.

The last map is evaluation by Lemma~\ref{lem:point-tower}. For a free module \(P\), \(\Hom_{\Db(A)}(P[-d],k)\) vanishes unless \(d=0\), in which case it is \(\Hom_k(P\otimes_A k,k)\). Thus evaluation is determined by the pairing on the degree-zero fiber. Since \(R_n=E_n\), in a homogeneous basis adapted to the slope filtration the only nonzero pairings are between a basis vector and its own dual. These diagonal tensors have weight zero, so evaluation annihilates \(L_n^+\).

For the first map put \(G=(E_0)_x\), using its split representative. The sheaf Ext groups from \(k_x\) are supported at \(x\), hence \(\RHom_X(k_x,E_0)\simeq\RHom_A(k,G)=U\). The localized unit \(k\to L_0\simeq G\otimes_\C U^\vee\) corresponds to \(\mathrm{id}_U\). By Lemma~\ref{lem:koszul-fiber}, its map on top Tor is the coevaluation tensor up to a common sign. Under \(R_0\simeq E_0\otimes K_X^{-1}[-n]\), a cohomology vector of weight \(\lambda\) in \(E_0\) corresponds to one of weight \(\lambda-\kappa\) in \(R_0\). Its dual coefficient has weight \(\kappa-\lambda\), so each diagonal term has total weight \(\kappa>0\). The composite with \(L_0\to L_0^-\) therefore induces zero on top Tor. Since \(L_0^-\) has finite free terms and zero differential, the first isomorphism of Lemma~\ref{lem:koszul-fiber} gives the vanishing of the composite.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:minifold}}\label{subsec:fano-proof}

\begin{proof}
\hypertarget{proof:minifold}{}The assertion is immediate in dimension zero. Assume \(n>0\), fix an ample divisor \(H\), and choose a closed point \(x\) in the common locally free locus of Section~\ref{subsec:slope}. Write \(A=\cO_{X,x}\) and \(k=k(x)\). If \(K_X\cdot H^{n-1}>0\), the \(n+1\) factors of the localized filtration of \(k_x\) satisfy the shortening conditions by Proposition~\ref{prop:local-vanishings}. Lemma~\ref{lem:shortening} then makes \(k\) a direct summand of an object filtered in the \(n\) factors
\[
 L_i^+\oplus L_{i+1}^-,\qquad 0\le i<n.
\]
Each is a finite direct sum of shifts of free \(A\)-modules, contrary to Lemma~\ref{lem:local-lower-bound}.

Thus \(K_X\cdot H^{n-1}\le0\). Proposition~\ref{prop:length} gives \(b_2(X)=1\), so \(\rho(X)=1\) and \(K_X\equiv cH\) for some \(c\in\R\). Since \(H^n>0\), we have \(c\le0\). Lemma~\ref{lem:canonical-nonzero} excludes \(c=0\). Thus \(-K_X\) is numerically a positive multiple of \(H\) and is ample.
\end{proof}

\subsection{The slope inequality for orthogonal blocks}

An orthogonal block contributes a direct sum of the factors used above. The same slope argument then gives the following conclusion.

\begin{proposition}\label{prop:block-slope}
Let \(X\) be smooth and projective of dimension \(n\ge2\) over \(\C\). Suppose that \(\Db(X)\) has a full exceptional collection arranged in \(n+1\) orthogonal blocks. For ample divisors \(H_1,\ldots,H_{n-1}\) one has
\[
 K_X\cdot H_1\cdots H_{n-1}\le0.
\]
If \(\rho(X)=1\), then \(X\) is Fano.
\end{proposition}

\begin{proof}
Write \(E_{i,a}\) for the members of block \(i\) and \(R_{i,a}\) for their right duals in the block filtration of Section~\ref{subsec:block-point}. Use slopes for the curve class \(\alpha=H_1\cdots H_{n-1}\) and set \(\kappa=K_X\cdot\alpha\). This class is movable, so the Harder--Narasimhan filtrations exist with the same functoriality and twist rules \cite{GKP}. Choose a closed point as above for all cohomology sheaves of the \(E_{i,a}\) and \(R_{i,a}\). Give each factor of the localized block filtration the direct sum of the weight filtrations of its summands. Every component of an adjacent map preserves weights by \eqref{eq:block-adjacent}.

By \eqref{eq:block-endpoints}, the last map is a sum of evaluations that annihilate positive weights. The first map has on top Tor a sum of coevaluations of weight \(\kappa\). If \(\kappa>0\), projection to the nonpositive quotient kills all these coevaluations. This quotient still has free terms and zero differential, so Lemma~\ref{lem:koszul-fiber} gives the vanishing of the projected map. The shortening lemma now gives a filtration with \(n\) split free factors of an object containing \(k\) as a direct summand. This contradicts Lemma~\ref{lem:local-lower-bound} and proves the inequality. For \(\rho(X)=1\) take all \(H_j\) equal and apply Lemma~\ref{lem:canonical-nonzero} to conclude as in Theorem~\ref{thm:minifold}.
\end{proof}
\section{Orthogonal blocks and Fano type}\label{sec:block}

\hypertarget{proof:block}{}We prove Theorem~\ref{thm:block}. Each block contributes one factor to the filtration of a point. At the minimum number of factors, the first-order maps between consecutive factors recover the top exterior pairing. The pairing will control both the base ideal and the image of an anticanonical linear system.

\subsection{The filtration associated with orthogonal blocks}\label{subsec:block-point}

Suppose a full collection is arranged in \(q\) blocks \(\cB_i=(E_{i,1},\ldots,E_{i,s_i})\), \(0\le i<q\). Orthogonality identifies the category generated by \(\cB_i\) with the direct sum of \(s_i\) copies of \(\Db(\C)\). The inclusion sends \((V_a)_a\) to \(\bigoplus_a E_{i,a}\otimes_\C V_a\), and both adjoints are computed componentwise.

Let \(R_{i,a}\) be the right mutation of \(E_{i,a}\) through the subsequent blocks, given by the shifted cone of Section~\ref{subsec:point}. Mutation through any other object in its own block is trivial. Thus
\[
 \RHom(R_{i,a},E_{j,b})\simeq
 \begin{cases}
   \C[0],&(i,a)=(j,b),\\
   0,&(i,a)\ne(j,b).
 \end{cases}
\]
Repeating the proof of Lemma~\ref{lem:point-tower} for the block inclusions gives distinguished triangles
\[
 T_{i+1}(F)\longrightarrow T_i(F)\longrightarrow P_i(F)
            \longrightarrow T_{i+1}(F)[1],
 \qquad T_0(F)=F,\quad T_q(F)=0,
\]
with
\[
 P_i(F)=\bigoplus_{a=1}^{s_i}E_{i,a}\otimes_\C\RHom(R_{i,a},F).
\]
The coefficient functor \(\RHom(R_{i,a},-)\) annihilates the other factors and recovers the \(a\)-th coefficient in block \(i\). The first map \(F\to P_0(F)\) is the tuple of adjunction units. The last map \(P_{q-1}(F)\to F\) is the sum of the evaluation counits. Thus
\begin{equation}\label{eq:block-endpoints}
 R_{0,a}\simeq E_{0,a}\otimes K_X^{-1}[-n],
 \qquad R_{q-1,b}=E_{q-1,b}.
\end{equation}
The first isomorphism induces Serre duality on the coefficient functors. For a closed point \(x\) with inclusion \(\iota_x:\{x\}\hookrightarrow X\), let \(k_x=\iota_{x*}\C\). By the top Koszul calculation, the quotient \(\omega_X[n]\to k_x\otimes\omega_X[n]\) induces an isomorphism on \(\Hom(k_x,-)\). Transitivity of the proper trace gives the Serre trace on this group by the canonical contraction
\[
 \iota_x^!\omega_X[n]\simeq
 \det(\mathfrak m_x/\mathfrak m_x^2)^\vee\otimes\omega_X|_x
 \simeq \C.
\]
In particular, the class of the identity of the top Koszul line \(K_X|_x\) has trace \(1\). This fixes the Serre-duality normalization of the coevaluation \(\eta\) in Lemma~\ref{lem:normalized}.

\begin{lemma}\label{lem:block-adjacent}
The component of \(\delta_i(F):P_i(F)\to P_{i+1}(F)[1]\) from the \(a\)-th to the \(b\)-th summand is induced by a sum of homogeneous tensors
\begin{equation}\label{eq:block-adjacent}
 f\otimes g,\qquad
 f\in\Hom^p(E_{i,a},E_{i+1,b}),\quad
 g\in\Hom^u(R_{i+1,b},R_{i,a}),\quad p+u=1.
\end{equation}
On the coefficient complex, \(g\) acts by precomposition.
\end{lemma}

\begin{proof}
The component is natural in \(F\) and compatible with shifts by the same projection argument as for Lemma~\ref{lem:global-coefficients}. Evaluate it on the identity coefficient of \(R_{i,a}\) at \(F=R_{i,a}\). Tensor--Hom and K\"unneth give the tensors \eqref{eq:block-adjacent}, and naturality on the shifted Hom classes recovers the component for every \(F\).
\end{proof}

Apply the filtration to \(F=k_x\) at a closed point \(x\) where the cohomology sheaves in question are locally free, and localize at \(x\). The fiber formula of Section~\ref{subsec:point} and the local splitting of Section~\ref{subsec:slope} give representatives \(L_i\) of the factors with finite free terms and zero differential. Lemma~\ref{lem:local-lower-bound} gives \(q\ge n+1\). See also \cite[Proposition~4.13 and Lemma~4.14, author version]{EL}.
\subsection{The evaluation identity on top exterior powers}\label{subsec:normalized}

Assume from now on that \(q=n+1\). Fix a closed point \(x\) where all the cohomology sheaves of the original and dual objects are locally free, and write \(A=\cO_{X,x}\) and \(k=k(x)\). The localized point filtration has factors \(L_0,\ldots,L_n\). Choose a frame of each cohomology sheaf and a local frame \(\ell\) of \(K_X^{-1}\). Under \eqref{eq:block-endpoints}, use the frame of \(\cH^r(E_{n,b})\) for \(\cH^r(R_{n,b})\), and the frame of \(\cH^r(E_{0,a})\) tensored by \(\ell\) for \(\cH^{r+n}(R_{0,a})\). We use these conventions also for rational frames.

In these frames, the matrix of an adjacent map on the free factors has terms \(f(z)\otimes g(x)^\vee\), with the graded tensor signs of Lemma~\ref{lem:block-adjacent}. Here \(f(z)\) denotes the matrix on cohomology near \(x\), and the coefficient \(g(x)^\vee\) is fixed. For \(v\in T_xX\), write \(\partial_i(v)\) for the degree-one first-order part. Thus in each term \(f(z)\) is replaced by \(v(f)(x)\).

Put \(L_i(x)=L_i\otimes_A k\) and let \(V_{i,a}\) be the graded fiber of the cohomology of \(E_{i,a}\). The identifications \eqref{eq:block-endpoints} give maps
\[
\begin{aligned}
 \eta&:K_X|_x\longrightarrow L_0(x)^{-n}
   =K_X|_x\otimes\bigoplus_a(V_{0,a}\otimes V_{0,a}^\vee)^0,\\
 \epsilon&:L_n(x)^0=\bigoplus_b(V_{n,b}\otimes V_{n,b}^\vee)^0
   \longrightarrow k.
\end{aligned}
\]
Here \(\eta\) is given by graded coevaluation on each summand, tensored with the canonical line, and \(\epsilon\) is the sum of the graded evaluations.

\begin{lemma}[Evaluation on top exterior powers]\label{lem:normalized}
For \(\omega_x\in K_X|_x\) and \(v_1,\ldots,v_n\in T_xX\),
\begin{equation}\label{eq:normalized}
 \epsilon\,\partial_{n-1}(v_n)\cdots\partial_0(v_1)\eta(\omega_x)
 =\sigma_n\,\omega_x(v_1,\ldots,v_n),\qquad \sigma_n\in\{1,-1\}.
\end{equation}
The sign is fixed by the mapping cone and tensor conventions. The formula holds for any frames as above. It gives the corresponding identity for rational frames, rational top forms, and rational vector fields over \(\C(X)\) and over every finite separable extension of \(\C(X)\).
\end{lemma}

\begin{proof}
Represent the localized filtration by a free complex \(C=(\bigoplus_{i=0}^n L_i,d)\simeq k\). Starting with \(C_n=L_n\), take a chain map \(u_i:L_i\to C_{i+1}[1]\) representing the connecting map, and use \(C_i=\operatorname{Cone}(-u_i[-1])\). Rotation gives the required triangle \(C_{i+1}\to C_i\to L_i\xrightarrow{u_i} C_{i+1}[1]\). Thus the differential of \(C=C_0\) strictly increases the index \(i\), and its block from \(L_i\) to \(L_{i+1}\) represents \(-\delta_i(k_x)\). Since both factors have zero differential, this block is determined by its cohomology maps.

Choose regular parameters \(t_1,\ldots,t_n\) at \(x\) and write \(d=d_0+\sum_jt_jD_j\) modulo \(\mathfrak m_x^2\). The equation \(d^2=0\) gives \(d_0D_j+D_jd_0=0\), so \(D_j\) induces an operator on homology. In the Koszul resolution on the ordered parameters the differential is \(\sum_j t_j c_j\), where \(c_j\) is contraction by the dual of the \(j\)-th basis vector. A comparison map \(h\) from \(C\) to this resolution lifting \(\mathrm{id}_k\) is a homotopy equivalence of free complexes. Write \(h=h_0+\sum_jt_jh_j\) modulo \(\mathfrak m_x^2\). The chain map equation gives
\[
 c_jh_0=h_0D_j+h_jd_0.
\]
On \(d_0\)-cycles the last term vanishes. Hence \(D(v)=\sum_j v(t_j)D_j\) induces contraction by \(v\) on \(\Tor_r^A(k,k)=\bigwedge^r(\mathfrak m_x/\mathfrak m_x^2)\). The product \(D(v_n)\cdots D(v_1)\) induces evaluation of a top covector on \((v_1,\ldots,v_n)\).

A product of \(n\) index-increasing maps on \(n+1\) factors must start at \(0\), end at \(n\), and increase the index by one at each step. In particular, a differential component skipping a block cannot contribute. Let \(p_0\) be the projection to \(L_0(x)\) and \(j_n\) the inclusion of \(L_n(x)\) in \(C\otimes_A k\). These are chain maps for \(d_0\), and
\[
 D(v_n)\cdots D(v_1)
 =(-1)^n j_n\,\partial_{n-1}(v_n)\cdots\partial_0(v_1)\,p_0.
\]
The component of the first unit for \(G=(E_{0,a})_x\) corresponds to the identity on \(\RHom_A(k,G)\). Lemma~\ref{lem:koszul-fiber} identifies \(H^{-n}(p_0)\) with \(\eta\) up to the common tensor sign of that lemma. The augmentation after derived reduction, followed by the map \(k\otimes_A^{\mathbf L}k\to k\), induces the identification \(\Tor_0^A(k,k)=k\). Its restriction along \(j_n\) in degree zero is \(\epsilon\), by the last counit. Only this restriction contributes. Together these identifications give \eqref{eq:normalized} at \(x\).

A homogeneous change of basis replaces \(d\) by \(GdG^{-1}\), preserving the decomposition into factors. The first-order part in the new basis is
\[
 D'(v)=G(x)D(v)G(x)^{-1}+[B_v,d'_0],
 \qquad B_v=v(G)(x)G(x)^{-1}.
\]
The commutator sends cycles to boundaries. Since each first-order operator preserves cycles and boundaries, the products agree on homology under the induced identification. This applies to changes of the original and dual frames, with the change on the coefficient evaluated at the fixed point.

Rational frames, forms and vector fields are regular on a common dense open, so the closed-point identity gives the rational identity. For a finite separable extension, normalize \(X\) in the extension and restrict to a dense open where the resulting map \(X'\to X\) is finite \'etale. At a closed point \(x'\) over \(x\), the pullback of the free resolution resolves \(k(x')\) because \(\mathfrak m_x\cO_{X',x'}=\mathfrak m_{x'}\). The parameters from \(x\) remain regular parameters. The closed-point calculation therefore applies on this locus in frames defined over the extended field.
\end{proof}
\subsection{Anticanonical sections obtained from traces}\label{subsec:traces}

Put \(L=K_X^{-1}\) and \(K=\C(X)\). The two tensor factors of the adjacent maps in \eqref{eq:block-adjacent} give sections of powers of \(L\) through traces of oriented cycles. We assign degree \(m\) to a section of \(L^m\). On a power \(L^M\) the traces will give a linear system whose image proves bigness and whose base ideal controls a general member. For \(v=\operatorname{ord}_D\) on a smooth birational model \(\mu:Y\to X\), write \(A_X(v)=1+\operatorname{ord}_D(K_Y-\mu^*K_X)\) for the log discrepancy.

\begin{proposition}[Anticanonical linear system generated by traces]\label{prop:trace-system}
Under the hypotheses of Theorem~\ref{thm:block}, the filtration associated with the orthogonal blocks determines an integer \(M\ge2\) and a nonzero subspace \(W\subset H^0(X,L^M)\) spanned by powers of ordinary traces of oriented cycles of morphisms between cohomology sheaves. For the associated rational map \(\phi_W:X\dashrightarrow\PP(W^\vee)\) and its base ideal \(\mathfrak b_W\), one has
\[
 \dim\overline{\phi_W(X)}=n,\qquad
 v(\mathfrak b_W)<M A_X(v)\quad\text{for every divisorial valuation }v\text{ over }X.
\]
\end{proposition}

\subsubsection*{Traces of oriented cycles}

For each pair of summands and each bidegree in \eqref{eq:block-adjacent}, let \(\alpha\in U\otimes V'\) be the coefficient tensor of the adjacent morphism, where \(U,V'\) are its two morphism spaces. Contraction with \(\alpha\) gives
\[
 U_\alpha=\operatorname{im}\bigl((V')^\vee\to U\bigr),\qquad
 V'_\alpha=\operatorname{im}\bigl(U^\vee\to V'\bigr).
\]
The tensor lies in \(U_\alpha\otimes V'_\alpha\). Expanding it in a basis of \(U_\alpha\) gives a corresponding basis of \(V'_\alpha\). These maps will induce the arrows.

Retain the objects \(E_{i,a}\) for \(0\le i\le n\) and \(R_{i,a}\) for \(1\le i<n\), using \eqref{eq:block-endpoints} for the dual objects in the first and last blocks. For each retained object \(P\) and degree \(r\) in which \(\cH^r(P)\) has positive generic rank, take a vertex \(\nu=(P,r)\) with sheaf \(F_\nu=\cH^r(P)/\mathrm{torsion}\). The cohomology maps induced by \(f\) and \(g\) descend to these torsion-free quotients. Their nonzero generic components give arrows
\[
 F_\nu\longrightarrow F_{\nu'}\otimes L^{w(e)},\qquad w(e)\in\{0,1\}.
\]
An arrow with target \(R_{0,a}\simeq E_{0,a}\otimes L[-n]\) has weight one. Its target degree is determined by the shift. All other arrows have weight zero. Vertices keep their labels even when their sheaves are isomorphic.

A cycle of total weight \(m\) induces a map \(F_\nu\to F_\nu\otimes L^m\). Its ordinary trace is a global section of \(L^m\), since \(F_\nu\) is locally free in codimension one and \(X\) is normal. Suppressing the summand and cohomological indices, the arrows have directions
\[
 E_0\longrightarrow\cdots\longrightarrow E_n=R_n
     \longrightarrow\cdots\longrightarrow R_1
     \xrightarrow{g_0} E_0\otimes L .
\]
The last arrow returns to the initial vertex with an anticanonical twist. Thus every cycle of positive length passes through an arrow of weight one. Paths of length zero give vertex projectors with constant trace.

\subsubsection*{Cycle traces on \(\PP^2\)}

Consider \((\cO(-2),\cO(-1),\cO)\) on \(\PP^2=\PP(V)\), with the convention that \(\PP(V)\) parametrizes lines. Write \(\lambda_i\) for the coordinates dual to a basis \(e_0,e_1,e_2\) of \(V\), and let \(Q\) be the universal quotient bundle. For a fixed point \(y\), the section \(\sum_i\lambda_i\otimes\bar e_i(y)\) of \(\cO(1)\otimes Q_y\) vanishes precisely at \(y\). Its Koszul resolution of \(k_y\) has terms \(\cO(-2)\otimes\bigwedge^2Q_y^\vee\), \(\cO(-1)\otimes Q_y^\vee\), and \(\cO\).

The resolution gives the factors of the semiorthogonal filtration. The two Koszul maps have the coordinate multiplications as their forward arrows. In reverse, the arrows go from \(\cO\) to \(Q\) and then to \(\det Q\) by exterior multiplication with the sections \(\bar e_i\). Indeed the middle dual object is \(Q[-1]\), and the coefficient maps in the Koszul resolution are contractions by the \(\bar e_i(y)\). Dualizing gives the indicated exterior products. A volume form on \(V\) identifies \(\det Q\) with \(\cO(1)\), under which \(\bar e_k\wedge\bar e_l\) is the linear form \(v\mapsto \det(v,e_k,e_l)\). The cycle based at the rank-one vertex \(\cO(-2)\) therefore has trace
\[
        \lambda_i\lambda_j\det(v,e_k,e_l)\in H^0(\PP^2,\cO(3)).
\]
As \(k,l\) vary, the determinants give the three coordinates up to sign. The degree-one traces thus span \(H^0(\PP^2,\cO(3))\) before powers are taken to form \(W\).

\subsubsection*{The trace algebra}

Let \(\mathcal R\) be the graded subalgebra of the section ring of \(L\) generated by all cycle traces. It is independent of the bases used to expand the coefficient tensors. Changing these bases replaces each arrow by a linear combination with the same source, target, and weight. Multilinearity of trace gives the inclusion between the two algebras, and the inverse change gives equality.

For the dimension vector \((\rk F_\nu)_\nu\), the invariant ring of the quiver representation space under the product of the general linear groups at the vertices is generated by traces of oriented cycles \cite[Theorem~1]{LBP}. It is finitely generated, so finitely many cycle traces suffice. Scaling the weight-one arrows commutes with the vertex group and gives the grading in which a cycle trace is homogeneous of its total weight. Thus the polynomial expression of any cycle trace can be taken homogeneous of that degree. Evaluating at the generic point and restoring the powers of \(L\) shows that \(\mathcal R\) is generated over \(\C\) by a finite list of nonzero sections
\[
 s_j\in H^0(X,L^{m_j}),\qquad m_j>0.
\]
The vanishing-order argument will show that this list is nonempty.

Choose a rational frame \(\ell\) of \(L\) and put \(\omega=\ell^{-1}\). Let \(F_i,G_i\) be matrices of the cohomology maps induced by an individual pair \(f,g\) at step \(i\). The coefficient point in the dual factor stays fixed in the differentiation of Section~\ref{subsec:normalized}. On a homogeneous component \(V\otimes (V')^\vee\simeq\Hom(V',V)\), the corresponding differentiated tensor acts on a matrix \(U\) by \(U\mapsto v(F_i)U G_i\), with the graded tensor sign. At the first endpoint, coevaluation gives the identity matrices in the frames of Section~\ref{subsec:normalized}. At the last endpoint, evaluation is trace on each degree with its graded sign. Therefore the left side of \eqref{eq:normalized} is a signed sum of terms
\begin{equation}\label{eq:trace-expansion}
 \tr\!\bigl(G_0\cdots G_{n-1}\,v_n(F_{n-1})\cdots v_1(F_0)\bigr).
\end{equation}
In each term the only arrow of weight one is \(G_0\). It is undifferentiated.

\subsection{Vanishing orders, bigness, and Fano type}\label{subsec:fano-type}

We use the trace pairing to choose bases in two situations. Over a valuation ring an integral model will control vanishing orders. Over the function field of the image, models of the simple quotients will control differentiation along the fibers of \(\phi_W\).

\begin{lemma}[Integral lattices and descent from traces]\label{lem:integral-traces}
Let \(V\) be a finite-dimensional representation of a finite quiver over a field \(K'\) of characteristic zero.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If \(K'\) is the fraction field of a discrete valuation ring \(\mathcal O\) and all cycle traces belong to \(\mathcal O\), the vertex spaces admit full \(\mathcal O\)-lattices preserved by the arrows.
\item If \(K'\) is algebraically closed and all cycle traces belong to an algebraically closed subfield \(k_0\subset K'\), every simple factor of \(V\) has a model over \(k_0\).
\end{enumerate}
A lattice is full if it is finitely generated over \(\mathcal O\) and spans the vertex space over \(K'\).
\end{lemma}

\begin{proof}
On the sum of the vertex spaces, extend each arrow by zero and include the vertex projectors. The trace of a word in these operators is zero, a vertex dimension, or a cycle trace. Let \(B\) be the algebra they generate and \(J\) its radical. The pairing \(\tr_V(bc)\) descends to \(B/J\) because \(J\) annihilates the simple quotients of \(V\). To check nondegeneracy, extend scalars to an algebraic closure. The radical commutes with this extension by separability of the semisimple quotient in characteristic zero. The ideal annihilating all the simple quotients of the extended module lowers a composition series and is nilpotent, since the extended action is faithful. Thus it is the radical, so every simple factor of the semisimple algebra occurs. On each matrix factor the pairing is the ordinary trace pairing multiplied by a positive integer multiplicity. It is therefore nondegenerate.

Choose words \(b_1,\ldots,b_d\) whose images \(\bar b_i\) form a basis of \(B/J\). The coordinates of any word \(b\) in this basis are obtained from \((\tr_V(bb_j))_j\) by inverting the Gram matrix \(G=(\tr_V(b_i b_j))_{i,j}\).

In \textup{(i)}, the \(\mathcal O\)-span of the images of all words lies in \((\det G)^{-1}\sum_i\mathcal O\bar b_i\). It is a finite \(\mathcal O\)-algebra containing \(1\), the sum of the vertex projectors. On each simple quotient of a \(B\)-composition series, the span obtained by applying this algebra to any full lattice is an invariant full lattice. The projectors split it, so choose its basis vertex by vertex and lift each basis vector within its vertex along the series. The arrows in these bases have integral diagonal blocks and all entries below the diagonal blocks are zero. If \(\varpi\) is a uniformizer and \(c\ge0\) bounds the pole orders above the diagonal blocks, multiply the basis lifts in the \(j\)-th quotient by \(\varpi^{cj}\). An entry from quotient \(j\) to quotient \(i<j\) acquires a factor \(\varpi^{c(j-i)}\). The rescaled basis thus gives integral arrow matrices and the required vertex lattices.

In \textup{(ii)}, the Gram matrix and the vectors of traces recovering the coordinates of the products \(b_i b_j\), the arrows, and the vertex projectors all have entries in \(k_0\). Thus the \(k_0\)-span of the basis is an algebra \(B_0\) containing the images of the arrows and projectors, with \(B_0\otimes_{k_0}K'\simeq B/J\). A nonzero radical of \(B_0\) would extend to a nonzero nilpotent ideal of \(B/J\), so \(B_0\) is semisimple. It is a product of matrix algebras over \(k_0\), and their standard simple modules give the desired models.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:trace-system}]
\emph{Vanishing orders.}
Fix \(v=\operatorname{ord}_D\) on a smooth model \(\mu:Y\to X\), set \(\mathcal O_v=\cO_{Y,\eta_D}\), and put \(a=A_X(v)\). This is a positive integer since \(X\) is smooth. Choose \'etale coordinates \(u_1,\ldots,u_n\) near a general point of \(D\) with \(D=(u_1=0)\), and put \(\varpi=u_1\). The derivations \(\partial_{u_i}\) preserve the local ring \(\mathcal O_v\). Choose a frame \(\omega\) of \(K_X\) near the generic point of the center of \(v\). Then
\[
 \mu^*\omega=J\,du_1\wedge\cdots\wedge du_n,\qquad v(J)=a-1.
\]
Write the arrow matrices using \(\ell=\omega^{-1}\). Since \(\ell\) is regular and nonvanishing at the generic point of the center, \(v(s_j)=v(s_j/\ell^{m_j})\).

Suppose that \(v(s_j)\ge m_j a\) for every \(j\), including the possibility of an empty list. Rescale each arrow of weight one by \(\varpi^{-a}\). A cycle of weight \(m\) has its trace multiplied by \(\varpi^{-ma}\). Since its scalar trace is a polynomial in the \(s_j/\ell^{m_j}\) homogeneous for the weight, every rescaled cycle trace is in \(\mathcal O_v\). Part \textup{(i)} of Lemma~\ref{lem:integral-traces} supplies vertex frames in which the rescaled arrows are integral. In these frames the original weight-one arrows have entries in \(\varpi^a\mathcal O_v\), and the other arrows are integral. The vertex identifications give the same frames at \(E_n\) and \(R_n\), and the frame at \(R_0\) is the frame at \(E_0\) tensored by \(\ell\) and shifted.

Evaluate \eqref{eq:normalized} in these rational frames with \(v_i=\partial_{u_i}\). The matrices \(v_i(F_j)\) are integral because the derivations preserve \(\mathcal O_v\). Each term of \eqref{eq:trace-expansion} contains the undifferentiated \(G_0\), of order at least \(a\). The sum lies in \(\varpi^a\mathcal O_v\). The right side of \eqref{eq:normalized} equals \(\sigma_n J\), of order \(a-1\). This contradiction shows the list is nonempty and that
\begin{equation}\label{eq:trace-order}
 \min_j\frac{v(s_j)}{m_j}<A_X(v)
\end{equation}
for every \(v\). Choose a common multiple \(M\ge2\) of the \(m_j\), put \(w_j=s_j^{M/m_j}\), and let \(W\subset H^0(X,L^M)\) be their span. Its base ideal is the image of \(W\otimes L^{-M}\to\cO_X\). Consequently \(v(\mathfrak b_W)/M=\min_j v(s_j)/m_j\), and the asserted bound follows.

\needspace{6\baselineskip}
\emph{Dimension of the image.}
Fix \(w_1\ne0\). The function field of \(\overline{\phi_W(X)}\) is
\[
 K_W=\C(w_j/w_1 : j)\subset K.
\]
In a finite separable extension of \(K\) choose a frame \(\ell\) of \(L\) with \(\ell^M=w_1\). Then
\[
 (s_j/\ell^{m_j})^{M/m_j}=w_j/w_1\in K_W.
\]
All cycle traces written in this frame are algebraic over \(K_W\), since they are polynomials in the \(s_j/\ell^{m_j}\).

Let \(k_0\) be the algebraic closure of \(K_W\) inside an algebraic closure \(\overline K\) of \(K\). By part \textup{(ii)} of Lemma~\ref{lem:integral-traces}, the simple quotients of a composition series have models over \(k_0\). Lift their bases along the composition series, vertex by vertex. The arrow matrices are block upper triangular for this common filtration with diagonal blocks over \(k_0\). These frames and \(\ell\) are defined over some finite separable extension \(K'/K\). At the endpoints they are tied by the vertex identifications and the chosen frame \(\ell\).

If \(\operatorname{trdeg}_\C K_W<n\), the extension \(K'/K_W\) has positive transcendence degree. A derivation with respect to a member of a transcendence basis extends by separability to a nonzero \(K_W\)-derivation \(v_1\) of \(K'\). Complete it to a \(K'\)-basis \(v_1,\ldots,v_n\) of \(\operatorname{Der}_{\C}(K',K')\). A \(K_W\)-derivation kills elements algebraic over \(K_W\), as follows by differentiating their separable minimal polynomials. Thus \(v_1(F_0)\) acts by zero on the associated graded of the common filtration. All other matrices in \eqref{eq:trace-expansion} preserve the filtration, since differentiating their zero entries below the diagonal blocks gives zero. Every term of \eqref{eq:trace-expansion} therefore has trace zero. On the other hand \eqref{eq:normalized} over \(K'\) evaluates the nonzero top form \(\ell^{-1}\) on a basis of derivations. This contradiction gives \(\operatorname{trdeg}_{\C}K_W=n\), as required.
\end{proof}

On blowing up a smooth surface at a point, the difference between the two orders in the first part of the proof is visible in the chart \(z_1=u,\ z_2=uw\). The pullback of \(dz_1\wedge dz_2\) is \(u\,du\wedge dw\), of order \(a-1=1\). The assumed lower bound on the cycle traces would have put the left side of \eqref{eq:normalized} in \((u^2)\).

\begin{proof}[Completion of the proof of Theorem~\ref{thm:block}]
\emph{The boundary.}
The rational map defined by \(W\) in Proposition~\ref{prop:trace-system} is generically finite onto its image, so \(L\) is big. The valuation inequality for its base ideal controls the boundary coefficients. On a log resolution \(h:Z\to X\) of \(\mathfrak b_W\), write \(\mathfrak b_W\cO_Z=\cO_Z(-E_W)\) and put
\[
 B_Z=E_W/M-(K_Z-h^*K_X).
\]
For every prime divisor \(D\) in its support, the coefficient is \(v_D(\mathfrak b_W)/M-A_X(v_D)+1<1\). The moving part of \(W\) on \(Z\) is basepoint-free. By Bertini a general moving member \(D'\) is smooth, has no component in common with the fixed or exceptional divisors, and meets their strata transversely. Thus \(B_Z+D'/M\) has simple normal crossings support with all coefficients less than one, since the new coefficient is \(1/M\le1/2\). For the corresponding member \(D_W\) on \(X\) one has
\[
 K_Z+B_Z+D'/M=h^*(K_X+D_W/M).
\]
Hence \(\Delta=D_W/M\) is effective, \((X,\Delta)\) is klt, and \(K_X+\Delta\sim_\Q0\).

\emph{Fano type.}
By Kodaira's lemma, write \(L\sim_\Q H+E\) with \(H\) ample and \(E\) effective. For rational \(0<\varepsilon<1\), put \(\Gamma=(1-\varepsilon)\Delta+\varepsilon E\). On a log resolution \(\mu:Y\to X\) of \(\Delta+E\), write
\[
 K_Y+B_\varepsilon=\mu^*(K_X+\Gamma).
\]
The coefficients of \(B_\varepsilon\) vary affinely with \(\varepsilon\) on a fixed simple normal crossings divisor. At \(\varepsilon=0\) they are all strictly below one by the klt property of \((X,\Delta)\). This remains true for small positive \(\varepsilon\), so \((X,\Gamma)\) is klt. Since \(K_X+\Delta\sim_\Q 0\), we have
\[
 -(K_X+\Gamma)\sim_\Q \varepsilon(L-E)\sim_\Q\varepsilon H .
\]
Thus \(A=-(K_X+\Gamma)\) is ample, giving Fano type (cf.~\cite[Lemma~2.2.4]{CHP}).

Now \(-K_X=A+\Gamma\). For any ample \(H_0\), we have \(A\cdot H_0^{n-1}>0\) and \(\Gamma\cdot H_0^{n-1}\ge0\). Hence \(K_X\cdot H_0^{n-1}<0\), and in Picard rank one this gives ampleness of \(-K_X\) as in Proposition~\ref{prop:block-slope}.
\end{proof}

The log Fano pair gives rational connectedness, and hence uniruledness, by Zhang's theorem \cite[Theorem~1]{Zhang}. Since \(X\) is smooth and hence \(\Q\)-factorial, it is a Mori dream space \cite[Corollary~1.3.2]{BCHM}. In particular, its Cox ring and its anticanonical ring are finitely generated.
\section{Collection length and obstructions to fullness}\label{sec:numerics}

\subsection{Collection length and Picard rank}

Two divisor classes are \emph{numerically equivalent} if they have the same degree on every integral curve. The space of real divisor classes modulo this equivalence is \(N^1(X)_{\R}\), whose dimension is the \emph{Picard rank} \(\rho(X)\).

Let \(b_j(X)=\dim_{\Q}H^j(X,\Q)\) and \(h^{p,q}(X)=\dim_{\C}H^q(X,\Omega_X^p)\). The topological Euler characteristic is \(\chi_{\mathrm{top}}(X)=\sum_j(-1)^j b_j(X)\). A full exceptional collection determines the Hochschild homology, and hence the total contribution of the Hodge numbers. Hard Lefschetz gives injections from divisor classes into the intermediate even cohomology groups. Counting these contributions gives the Picard-rank estimate used in the introduction.

\begin{proposition}\label{prop:length}
Let \(X\) be a smooth projective variety of dimension \(n\) over \(\C\) admitting a full exceptional collection of length \(r\). Then \(h^{p,q}(X)=0\) for \(p\ne q\), \(\chi(\cO_X)=1\), and
\begin{equation}\label{eq:length}
 r=\chi_{\mathrm{top}}(X)=\sum_{p=0}^n b_{2p}(X).
\end{equation}
In particular \(r\ge n+1\), with equality precisely when the Hodge and rational Betti numbers are those of \(\PP^n\). Moreover, \(b_2(X)=\rho(X)\). If \(n\ge2\), then
\begin{equation}\label{eq:rho}
 r\ge2+(n-1)\rho(X).
\end{equation}
For odd \(n\), the integer \(r\) is even.
\end{proposition}

\begin{proof}
Hochschild homology, denoted \(\HH_\bullet(X)\), is additive for semiorthogonal decompositions, and an exceptional object contributes one copy of \(\C\) in degree zero. A full collection therefore gives \(\HH_0(X)\simeq\C^r\) and \(\HH_\ell(X)=0\) for \(\ell\ne0\). The Hochschild--Kostant--Rosenberg isomorphism
\[
 \HH_\ell(X)\simeq\bigoplus_{p-q=\ell}H^q(X,\Omega_X^p)
\]
forces every off-diagonal Hodge number to vanish and proves \eqref{eq:length}. Connectedness gives \(h^{0,0}(X)=1\), while the vanishing of \(h^{0,q}(X)\) for \(q>0\) gives \(\chi(\cO_X)=1\). These consequences of Hochschild additivity and the Hochschild--Kostant--Rosenberg isomorphism are discussed in \cite{KuzHH}.

The powers of an ample class \(h\) are nonzero in every even degree, so \eqref{eq:length} gives \(r\ge n+1\). Equality means that each even Betti number is one. The off-diagonal vanishing then determines all the Hodge numbers. Since \(H^2(X,\C)\) has type \((1,1)\), the Lefschetz \((1,1)\)-theorem makes \(H^2(X,\Q)\) spanned by divisor classes. Over \(\Q\), the Hodge index theorem identifies numerical and homological equivalence of divisors for \(n\ge2\). For curves both are given by degree, and in dimension zero both ranks vanish. Thus \(b_2(X)=\rho(X)\). For \(n\ge2\), Hard Lefschetz makes
\[
 h^{p-1}:H^2(X,\Q)\longrightarrow H^{2p}(X,\Q)
 \qquad (1\le p\le n-1)
\]
injective, since composition with \(h^{n-p-1}\) gives the isomorphism \(h^{n-2}:H^2(X,\Q)\to H^{2n-2}(X,\Q)\). Every intermediate even Betti number is therefore at least \(\rho(X)\), which gives \eqref{eq:rho}. If \(n\) is odd, Poincar\'e duality pairs all the terms of \eqref{eq:length} into equal pairs, so \(r\) is even.
\end{proof}

The estimate \eqref{eq:rho} shows why increasing the Picard rank requires extra objects. A divisor class independent of the ample class contributes in all \(n-1\) intermediate even degrees. Picard rank at least two first becomes possible at length \(2n\), attained by the projective bundles of Section~\ref{subsec:bundles}.

\begin{proof}[Proof of Corollary~\ref{cor:short}]
\hypertarget{proof:short}{}Fullness gives \eqref{eq:rho}, so \(r<2n\) forces \(\rho(X)=1\). The arrangement in \(n+1\) orthogonal blocks then allows us to apply Proposition~\ref{prop:block-slope}.
\end{proof}

We will also use the following consequence of fullness for line bundles. Write \(K_0(X)\) for the Grothendieck group of \(\Db(X)\), with the relation \([B]=[A]+[C]\) for each distinguished triangle \(A\to B\to C\to A[1]\), and \(\Pic(X)\) for the group of line bundles under tensor product.

\begin{lemma}\label{lem:canonical-nonzero}
If a positive-dimensional smooth projective variety \(X\) admits a full exceptional collection, every numerically trivial line bundle on \(X\) is trivial. In particular, \(\Pic(X)\) has no torsion and \(K_X\) is not numerically trivial.
\end{lemma}

\begin{proof}
The classes of a full collection form a basis of \(K_0(X)\), and the Euler pairing
\[
 \chi(A,B)=\sum_p(-1)^p\dim\Hom(A,B[p])
\]
is unimodular, because its matrix in this basis is upper triangular with diagonal entries one. If \(M\) is numerically trivial, Riemann--Roch gives \(\chi(A,M)=\chi(A,\cO_X)\) for every \(A\), since each term of the difference pairs \(c_1(M)\) with a rational one-cycle \cite[Chapter~15]{Fulton}. Unimodularity yields \([M]=[\cO_X]\). Taking determinants then gives \(M\simeq\cO_X\).

In particular, a numerically trivial \(K_X\) would be trivial. Serre duality would then give \(\Hom(E,E[n])\simeq\Hom(E,E)^\vee\ne0\) for any exceptional object \(E\), which is impossible when \(n>0\).
\end{proof}

\subsection{Geometric consequences}\label{subsec:minifold-consequences}

Projective spaces, smooth odd-dimensional quadrics, the del Pezzo threefold \(V_5\), and the prime Fano threefolds \(V_{22}\) of genus twelve are classical examples of minifolds \cite{Beilinson,Kapranov,OrlovVfive,KuzVtwentytwo}. A smooth projective curve admitting a full exceptional collection has \(H^1(X,\cO_X)=0\) by Proposition~\ref{prop:length}, so it is \(\PP^1\). Galkin, Katzarkov, Mellit, and Shinder classified minifolds in dimensions two and three \cite[Theorem~1.1, (1)--(2)]{GKMSmin}. In dimension two the only example is \(\PP^2\). In dimension three the list is \(\PP^3,Q^3,V_5,V_{22}\).

Nordskova and Van den Bergh proved that on a smooth projective threefold admitting a full exceptional collection of four vector bundles, every full exceptional collection consists of shifts of vector bundles \cite[Theorem~1.5]{NVdB}.

By Theorem~\ref{thm:minifold}, minifolds are smooth Fano varieties. The results of J.~Kollár, Y.~Miyaoka, and S.~Mori therefore imply that they are rationally connected and bounded in each fixed dimension \cite{KMM}. In particular, for each \(n\) there is a projective family over a complex scheme of finite type in which every minifold of dimension \(n\) occurs up to isomorphism as a fiber.

\begin{proof}[Proof of Corollary~\ref{cor:four-dimensional}]
\hypertarget{proof:four-dimensional}{}Let \(X\) be a minifold of dimension four. Theorem~\ref{thm:minifold} makes \(X\) Fano, and \cite[Theorem~1.1, (3)]{GKMSmin} identifies the only Fano minifold of dimension four as \(\PP^4\).
\end{proof}

\subsection{An obstruction from Kodaira dimension}\label{subsec:nonfullness}

\begin{proof}[Proof of Corollary~\ref{cor:fake}]
\hypertarget{proof:fake}{}Suppose that \(X\) admits a full exceptional collection of length \(r\). Proposition~\ref{prop:length} gives \(r=\chi_{\mathrm{top}}(X)=n+1\). Thus \(X\) is a minifold and is Fano by Theorem~\ref{thm:minifold}. Since \(n\ge1\), the antiample line bundles \(\omega_X^{\otimes m}\) have no nonzero sections for \(m>0\). Hence \(\kappa(X)=-\infty\), contrary to the hypothesis.
\end{proof}

In particular, the corollary applies to every smooth projective \(n\)-fold of general type, \(n\ge1\), with the rational Betti numbers of \(\PP^n\).

For an exceptional collection \(\cE=(E_1,\ldots,E_r)\), its right orthogonal is the subcategory
\[
 \cE^\perp=\{F\in\Db(X):\RHom(E_i,F)=0\text{ for all }i\}.
\]
The subcategory generated by an exceptional collection is admissible, so it and its right orthogonal form a semiorthogonal decomposition. Consequently this right orthogonal is zero exactly when the collection is full.

Suppose now that \(X\) has dimension \(n\ge1\), nonnegative Kodaira dimension, and the rational Betti numbers of \(\PP^n\). Let \(\cE\) have length \(n+1\). The powers of an ample class span the even cohomology of \(X\), and its odd cohomology vanishes. Since the power of degree \(2p\) has Hodge type \((p,p)\), these facts determine the Hodge numbers as well. Thus the Hochschild--Kostant--Rosenberg isomorphism gives \(\HH_0(X)\simeq\C^{n+1}\) and \(\HH_\ell(X)=0\) for \(\ell\ne0\). Hochschild additivity gives \(\HH_\bullet(\cE^\perp)=0\), while Corollary~\ref{cor:fake} gives \(\cE^\perp\ne0\). This is an \(H\)-phantom in the terminology of S.~Galkin, L.~Katzarkov, A.~Mellit, and E.~Shinder \cite{GKMSmin,GKMSplanes}.

For the prescribed line-bundle collections of S.~Galkin, L.~Katzarkov, A.~Mellit, and E.~Shinder, non-fullness already follows from the coherent-sheaf Fano theorem \cite[proof of Corollary~3.2]{GKMSmin}. They also use the nonvanishing of \(H_1(X,\Z)\) to exclude full exceptional collections on fake projective planes and arithmetic fake projective fourspaces \cite[Proposition~2.1(3)--(4) and Section~2]{GKMSmin}.

\needspace{6\baselineskip}
\begin{example}[A non-full exceptional collection of length three]
A \emph{fake projective plane} is a smooth projective surface with the rational Betti numbers of \(\PP^2\) that is not isomorphic to \(\PP^2\). Let \(S\) be one of the six such surfaces with automorphism group of order \(21\). By \cite[Theorem~1.2]{GKMSmin}, there is an ample line bundle \(L\) with \(L^{\otimes3}\simeq\omega_S\) such that
\[
 (\cO_S,L^{-1},L^{-2})
\]
is an exceptional collection. Its length is \(3\), the numerical lower bound for a full exceptional collection on a surface, and it consists of three singleton blocks. Since \(\chi_{\mathrm{top}}(S)=3\) and \(K_S\) is ample, Corollary~\ref{cor:fake} gives a nonzero right orthogonal. Its Hochschild homology vanishes by the preceding argument.
\end{example}

\subsection{Compact ball quotients}\label{subsec:ball}

A \emph{smooth compact ball quotient} is a quotient \(X=\mathbf B^n/\Gamma\), where \(\mathbf B^n\subset\C^n\) is the complex unit ball and \(\Gamma<\operatorname{PU}(n,1)\) is a torsion-free cocompact lattice. Such a quotient is projective and has ample canonical bundle.

\begin{proof}[Proof of Corollary~\ref{cor:ball}]
\hypertarget{proof:ball}{}Suppose that \(X=\mathbf B^n/\Gamma\) admits a full exceptional collection of length \(r\). Proposition~\ref{prop:length} gives \(\chi(\cO_X)=1\) and \(r=\chi_{\mathrm{top}}(X)\). By Hirzebruch proportionality \cite[Satz~4]{Hirzebruch}, the Chern numbers of \(X\) are those of the compact dual \(\PP^n\) multiplied by a single constant \(\lambda\). Applying this to the top Chern class and the Todd genus gives
\[
 \chi_{\mathrm{top}}(X)=\lambda(n+1),\qquad \chi(\cO_X)=\lambda.
\]
Since \(\chi(\cO_X)=1\), we have \(\lambda=1\) and hence \(r=n+1\). Thus \(X\) is a minifold. Theorem~\ref{thm:minifold} makes \(-K_X\) ample, contradicting ampleness of \(K_X\).
\end{proof}

An earlier proof via arithmeticity appears in \cite[Corollary~1.7]{CardosoArithmeticity}.
\section{Coherent sheaves and weak Fano varieties}\label{sec:coherent}

The hypothesis that the exceptional objects are shifts of sheaves makes it possible to use ordinary evaluation. We first relate this evaluation to the global dimension of a tilting algebra. Its restrictions to curves and to fibers give two tests for positivity of the anticanonical bundle.

In this section, pullbacks and tensor products of coherent sheaves are ordinary unless a derived operation is specified. We call \(X\) \emph{weak Fano} if \(-K_X\) is nef and big. For smooth projective \(X\), the basepoint-free theorem then makes \(-K_X\) semiample, since \((-K_X)-K_X=-2K_X\) is nef and big \cite[Theorem~3.3]{KM}.

\subsection{Ordinary evaluation}\label{subsec:tilting-input}

A coherent sheaf \(T\) on \(X\) is \emph{tilting} if it generates \(\Perf(X)\) as a thick subcategory and \(\Ext_X^q(T,T)=0\) for \(q>0\). Its negative self-Ext groups vanish because \(T\) is a sheaf.

\begin{theorem}[Coherent tilting criterion]\label{thm:coherent-tilting}
Let \(X\) be a smooth projective variety of dimension \(n\ge1\) over \(\C\). If \(X\) admits a coherent tilting sheaf \(T\) with \(\operatorname{gldim}\End_X(T)\le n\), then \(K_X^{-1}\) is semiample and big.
\end{theorem}

Tomonaga proved the criterion for tilting bundles over arbitrary fields \cite[Theorem~3.1]{Tomonaga}. The extension to coherent sheaves allows torsion. The bound on global dimension is essential. Every smooth projective rational surface admits a tilting bundle by Hille and Perling \cite{HP}, and the surfaces of Section~\ref{subsec:pencil} can have nonpseudoeffective anticanonical class.

Put \(L=K_X^{-1}\) and \(\Lambda=\End_X(T)\), and assume \(\operatorname{gldim}\Lambda\le n\). The tilting equivalence
\[
 \Phi=\RHom_X(T,-):\Perf(X)\xrightarrow{\sim}
              \Db(\operatorname{mod}\text{-}\Lambda)
\]
takes \(T\) to \(\Lambda\), where \(\operatorname{mod}\text{-}\Lambda\) denotes the category of finite-dimensional right \(\Lambda\)-modules. It identifies the Serre functor with \(-\otimes_\Lambda^{\mathbf L}D\Lambda\), where \(D\Lambda=\Hom_\C(\Lambda,\C)\). Thus tensoring by \(L\) corresponds to \(\RHom_\Lambda(D\Lambda,-)[n]\). Since the right module \(D\Lambda\) has projective dimension at most \(n\), this functor preserves the subcategory of complexes with cohomology in degrees at most zero. Iterating from \(\Phi(T)=\Lambda\) gives
\begin{equation}\label{eq:anticanonical-ext}
 \Ext_X^q(T,T\otimes L^m)=0\qquad(q>0,\ m\ge0).
\end{equation}
This is the vanishing in Tomonaga's characterization of tilting sheaves of minimal global dimension \cite[Proposition~1.6]{Tomonaga}.

Since \(T\) and \(T\otimes L\) are sheaves, their negative Ext groups vanish as well. Thus \(\Phi(T\otimes L)\) is the module \(M=\Hom_X(T,T\otimes L)\) concentrated in degree zero. Its inverse image is \(M\otimes_\Lambda^{\mathbf L}T\simeq T\otimes L\). A projective resolution of \(M\) in nonpositive degrees computes this derived tensor product. Its degree-zero cohomology is the ordinary tensor product, so evaluation induces a surjection
\begin{equation}\label{eq:tilting-evaluation}
 M\otimes_\C T\twoheadrightarrow M\otimes_\Lambda T
             \xrightarrow{\sim} T\otimes L.
\end{equation}
The sheaf \(T\) has full support because the objects of \(\Perf(X)\) supported on \(\Supp T\) form a thick subcategory containing \(T\), hence also \(\cO_X\).

\subsection{Restriction to curves}\label{subsec:curve-nefness}

\begin{lemma}\label{lem:twisted-nef}
Let \(X\) be an integral projective variety over \(\C\). Suppose \(T\) is a coherent sheaf with full support and \(L\) is a line bundle. If \(T\otimes L\) is a quotient of a finite direct sum of copies of \(T\), then \(L\) is nef.
\end{lemma}

\begin{proof}
Let \(C\subset X\) be an integral curve and let \(\nu:\widetilde C\to X\) be its normalization followed by the inclusion. Write \(F=\nu^*T/\mathrm{torsion}\) and \(L_C=\nu^*L\). The generic fiber of \(\nu^*T\) is \(T_{\eta_C}\otimes_{\cO_{X,\eta_C}}\kappa(\eta_C)\), which is nonzero by full support and Nakayama's lemma. Thus \(F\) is a vector bundle of positive rank on \(\widetilde C\).

Pullback is right exact, so the pulled-back map is surjective. Each component sends torsion into torsion, and tensoring by \(L_C\) commutes with taking the torsion-free quotient. Thus it induces a surjection \(F^{\oplus s}\twoheadrightarrow F\otimes L_C\). The minimum Harder--Narasimhan slope of a bundle quotient is at least the minimum slope of its source. Since tensoring by a line bundle adds its degree to every slope,
\[
 \mu_{\min}(F)+\deg L_C=\mu_{\min}(F\otimes L_C)
        \ge\mu_{\min}(F^{\oplus s})=\mu_{\min}(F).
\]
It follows that \(L\cdot C=\deg L_C\ge0\).
\end{proof}

\subsection{Proof of the coherent tilting criterion}\label{subsec:tilting-criterion-proof}

By Lemma~\ref{lem:twisted-nef}, evaluation already gives nefness. To obtain both semiampleness and bigness from the tilting hypothesis, we first test evaluation on the stable base locus and then use the vanishing \eqref{eq:anticanonical-ext}.

\begin{proof}[Proof of Theorem~\ref{thm:coherent-tilting}]
\hypertarget{proof:coherent-tilting}{}Put \(L=K_X^{-1}\) and \(M=\Hom_X(T,T\otimes L)\) as in Section~\ref{subsec:tilting-input}. Let \(Q=T/T_{\mathrm{tor}}\), where \(T_{\mathrm{tor}}\) is the torsion subsheaf. Since \(T\) has full support, \(Q\) has positive rank \(d\). Every map \(T\to T\otimes L\) sends \(T_{\mathrm{tor}}\) into \(T_{\mathrm{tor}}\otimes L\), so \eqref{eq:tilting-evaluation} gives a surjection \(M\otimes_\C Q\twoheadrightarrow Q\otimes L\).

Suppose that a closed point \(x\) belongs to the stable base locus of \(L\), the intersection of the base loci of all positive powers. Since \(Q\) has positive rank, its support is all of \(X\), so its fiber \(V=Q_x\otimes_{\cO_{X,x}}\kappa(x)\) is nonzero by Nakayama's lemma. Trivialize \(L|_x\) and let \(u_1,\ldots,u_s\) be the operators on \(V\) induced by a basis of \(M\). Evaluation gives \(\sum_i u_i(V)=V\). We use the characteristic-polynomial argument of \cite[Proposition~3.2]{Tomonaga} on these operators.

A nonempty word \(w\) of length \(\ell\) in the \(u_i\) is the fiber operator of a twisted composition \(\phi_w:Q\to Q\otimes L^\ell\). On the locally free locus of \(Q\), the characteristic coefficients of \(\phi_w\) are sections of \(L^{j\ell}\) for \(1\le j\le d\). The complement of this locus has codimension at least two, since a torsion-free module over a discrete valuation ring is free. Normality of \(X\) extends the coefficients across this complement. The twisted Cayley--Hamilton identity extends as an equation of maps \(Q\to Q\otimes L^{d\ell}\), since its target is torsion-free. The coefficients are sections of positive powers of \(L\), so they all vanish at the stable base point \(x\). Passing to \(V\) in the extended identity gives \(w^d=0\), with \(d\) the generic rank of \(Q\). This also holds for fibers of dimension greater than \(d\).

Let \(J\subseteq\End_\C(V)\) be the linear span of the nonempty words. It is closed under multiplication. For every \(b\in J\), the powers \(b^m\), \(m\ge1\), are linear combinations of words of trace zero. Newton's identities then show that every \(b\in J\) is nilpotent. The ideal \(J\) of \(\C\,\mathrm{id}_V+J\) is contained in its Jacobson radical, since \(1-ha\) is invertible for every \(a\in J\) and \(h\in \C\,\mathrm{id}_V+J\). The equality \(JV=V\) contradicts Nakayama's lemma. Thus the stable base locus is empty. Take finitely many sections of positive powers of \(L\) whose nonvanishing loci cover \(X\). Powers of these sections of a common degree generate a single positive power of \(L\), proving semiampleness.

For bigness, the derived unit and trace give
\[
 \cO_X\longrightarrow T^\vee\otimes^{\mathbf L}T
             \longrightarrow \cO_X.
\]
The composite is multiplication by \(d\) at the generic point, where \(T\) is a vector space of dimension \(d\), and hence everywhere. Dividing the trace by \(d\) splits the unit over \(\C\). Tensoring by \(L^m\) and using \eqref{eq:anticanonical-ext} gives
\begin{equation}\label{eq:anticanonical-vanishing}
 H^q(X,L^m)=0\qquad(q>0,\ m\ge0).
\end{equation}
For tilting bundles, this trace argument and vanishing appear in \cite[Corollary~4.5]{Chan} and \cite[Proposition~3.3]{Tomonaga}.

To deduce bigness, we use the Leray argument of \cite[v3, Proposition~3.6]{Tomonaga}. Let \(f:X\to Z\) be the morphism onto the projective image of a globally generated power \(L^k\), and write \(L^k=f^*H\) with \(H\) ample on \(Z\). Since \(\omega_X\otimes f^*H^m=L^{km-1}\), its higher cohomology vanishes for \(m\ge1\) by \eqref{eq:anticanonical-vanishing}. For \(m\) sufficiently large, the projection formula, Serre vanishing on \(Z\), and Leray give
\[
 H^0(Z,R^qf_*\omega_X\otimes H^m)
  \simeq H^q(X,\omega_X\otimes f^*H^m)=0
           \qquad(q>0).
\]
A nonzero coherent sheaf admits a nonzero global section after a sufficiently large ample twist. It follows that \(R^qf_*\omega_X=0\) for all \(q>0\). If \(\dim Z<n\), then \(H^n(X,\omega_X)=H^n(Z,f_*\omega_X)=0\), contrary to Serre duality. Thus \(\dim Z=n\), and \(L\) is big.
\end{proof}

\subsection{Coherent-sheaf blocks and boundedness}\label{subsec:coherent-corollaries}

\begin{proof}[Proof of Theorem~\ref{cor:coherent-blocks}]
\hypertarget{proof:coherent-blocks}{}Shift each object into degree zero. The shifted collection is full and has the same graded orthogonality between its distinct objects in each block and the same semiorthogonality between blocks. It is a full collection of coherent sheaves in \(n+1\) orthogonal blocks on an \(n\)-fold, so Bondal's theorem makes it strong \cite[Theorem~9.5]{Bondal}, \cite[Proposition~3.8(1)]{CMR}. Its direct sum \(T\) is a coherent tilting sheaf.

Write \(\Lambda=\End_X(T)\). For a member \(E_{i,a}\) of block \(i\in\{0,\ldots,n\}\), let \(e_{i,a}\) be its idempotent in \(\Lambda\). The strictly off-diagonal block entries form a nilpotent ideal, with quotient the product of the scalar diagonal algebras. This ideal is therefore \(\operatorname{rad}\Lambda\). Let \(P_{i,a}=e_{i,a}\Lambda\) be the indecomposable projective right module and \(S_{i,a}\) its simple top. The \((j,b)\)-component of \(P_{i,a}\) is \(\Hom_X(E_{j,b},E_{i,a})\). Hence all composition factors of \(\operatorname{rad}P_{i,a}\) have block index \(j<i\). In block \(0\) the simple tops are projective. Inductively, for \(i>0\) the composition factors give \(\operatorname{pd}_\Lambda\operatorname{rad}P_{i,a}\le i-1\), and the exact sequence \(0\to\operatorname{rad}P_{i,a}\to P_{i,a}\to S_{i,a}\to0\) gives \(\operatorname{pd}_\Lambda S_{i,a}\le i\). Consequently \(\operatorname{gldim}\Lambda\le n\).

By Theorem~\ref{thm:coherent-tilting}, \(K_X^{-1}\) is semiample and big.
\end{proof}

\begin{corollary}\label{cor:bounded-blocks}
For each \(n\ge2\), the smooth projective varieties of dimension \(n\) over \(\C\) admitting a full exceptional collection of shifts of coherent sheaves in \(n+1\) orthogonal blocks form a bounded family. There is an integer \(N(n)\), depending only on \(n\), such that every such collection has length at most \(N(n)\).
\end{corollary}

\begin{proof}
These varieties are weak Fano by Theorem~\ref{cor:coherent-blocks}. The pair \((X,0)\) is \(1\)-log canonical by smoothness, and \(K_X^{-1}\) is nef and big. Birkar's boundedness theorem therefore applies \cite[Theorem~1.1]{Birkar}.

The dimensions of the rational cohomology groups of the fibers are constructible in a complex projective family, and a bounded family is parametrized by a scheme of finite type. Thus the total Betti numbers take only finitely many values. By \eqref{eq:length}, the length of a full exceptional collection equals the total Betti number.
\end{proof}

The same argument bounds the varieties of each fixed dimension satisfying Theorem~\ref{thm:coherent-tilting} and the lengths of their full exceptional collections whenever these exist.
\section{Examples and sharpness}\label{sec:examples}

Quadrics and products of projective spaces illustrate the block condition. The fake projective planes in Section~\ref{subsec:nonfullness} show the role of fullness. Projective bundles test the length threshold \(2n\). The final constructions exhibit failure of ampleness with \(n+1\) blocks, and failure of pseudoeffectivity and unbounded collection length with \(n+2\) blocks.

\subsection{Quadrics and spinor blocks}

Let \(Q^n\subset\PP^{n+1}\) be a smooth quadric, with \(n\ge2\), and let \(\cO(1)\) be its hyperplane bundle. Choose the twists of the spinor bundles so that Kapranov's collections are written as
\[
 \bigl(\cS,\cO,\cO(1),\ldots,\cO(n-1)\bigr)
 \quad\text{if }n\text{ is odd},
\]
and
\[
 \bigl(\cS_+,\cS_-,\cO,\cO(1),\ldots,\cO(n-1)\bigr)
 \quad\text{if }n\text{ is even}.
\]
These collections are full and strong \cite{Kapranov}. In even dimension the two spinor bundles are mutually orthogonal in every degree \cite[Example~3.2,~(3)]{CMR}. They therefore form one block alongside the \(n\) singleton line-bundle blocks. In the notation of that example, \(\cS=\Sigma(-1)\), or \(\cS_+=\Sigma_1(-1)\) and \(\cS_-=\Sigma_2(-1)\). Tensoring the collection there by \(\cO(n-1)\) gives the displayed formulas.

An odd-dimensional quadric is thus a minifold. In even dimension the two spinor bundles give length \(n+2\) in \(n+1\) blocks. For even \(n\ge4\), the Picard rank is one, so Proposition~\ref{prop:block-slope} gives the Fano conclusion. The quadric surface \(\PP^1\times\PP^1\) has Picard rank two and illustrates Theorem~\ref{cor:coherent-blocks}.

\subsection{Products of projective spaces}

Products provide further block collections by grouping external tensor products according to the sum of their block indices. The following rule will also carry the two surface constructions below to higher dimensions.

\begin{lemma}\label{lem:product-blocks}
Let \(U\) and \(V\) be smooth projective varieties with full exceptional collections in \(q\) and \(s\) orthogonal blocks, indexed by \(0,\ldots,q-1\) and \(0,\ldots,s-1\). Put the external tensor products from blocks \(i,j\) in block \(i+j\). In this order they form a full exceptional collection in \(q+s-1\) orthogonal blocks on \(U\times V\). If the original collections are strong, the product collection is strong.
\end{lemma}

\begin{proof}
Künneth for derived Hom shows that every external tensor product in the proposed collection is exceptional. To check orthogonality, consider pairs of block indices \((i,j)\) and \((i',j')\) with the same sum. If \(i<i'\), then \(j>j'\), so in each direction of Hom one factor vanishes by semiorthogonality. When the pairs coincide, distinct external tensor products are orthogonal on at least one factor. A morphism from a block of larger total index to one of smaller total index decreases the block index on at least one factor and therefore vanishes. Künneth proves the required vanishings and preserves concentration of Hom in degree zero.

Let \(L_U\) and \(L_V\) be very ample line bundles on the two factors and put \(L=L_U\boxtimes L_V\). Fullness on the factors and exactness of external tensor product in each variable put every power of \(L\) in the subcategory generated by the product collection. For an object \(F\) in its right orthogonal, testing against \(L^{-m}\) gives vanishing of the hypercohomology of \(F\otimes L^m\) for \(m>0\). Serre vanishing and global generation in large twists force its cohomology sheaves to vanish. The product collection is exceptional and hence admissible, so it is full.
\end{proof}

Applying the lemma to Beilinson's collections on the factors of \(\PP^{a_1}\times\cdots\times\PP^{a_t}\) groups their external tensor products by total twist. If \(n=\sum_\nu a_\nu\), there are \(n+1\) blocks \cite[Example~3.2,~(4)]{CMR}. In particular, \(\PP^1\times\PP^1\) has blocks
\[
 (\cO),\qquad (\cO(1,0),\cO(0,1)),\qquad (\cO(1,1)).
\]
When there are at least two positive-dimensional factors, these examples have the minimum number of blocks, \(n+1\), and Picard rank greater than one. Their anticanonical bundles are ample. In Section~\ref{subsec:nonfano-blocks}, the same number of blocks occurs on a variety containing a curve of anticanonical degree zero.

Kapranov's Grassmannian collections give further classical illustrations. Grouping their Schur bundles by the size of the indexing partition gives \(\dim X+1\) orthogonal blocks \cite[Example~3.2,~(2)]{CMR}, although their lengths can exceed the short-collection bound of Corollary~\ref{cor:short}.

\subsection{The length threshold}\label{subsec:bundles}

The Picard-rank estimate is sharp at length \(2n\). Fix integers \(n\ge2\) and \(a\ge0\), and use the convention parametrizing one-dimensional quotients to set
\[
 X_a=\PP_{\PP^{n-1}}(\cO\oplus\cO(a)).
\]
Write \(h\) for the pulled-back hyperplane class and \(\xi=c_1(\cO_{X_a}(1))\). Orlov's projective-bundle formula combines two copies of Beilinson's collection on the base into a full exceptional collection of length \(2n\) \cite{Orlov}. Here \(\rho(X_a)=2\), and
\[
 -K_{X_a}=2\xi+(n-a)h.
\]
Its degree on a line in the section defined by the quotient onto \(\cO\) is \(n-a\). Thus \(X_a\) is not Fano for \(a\ge n\), and its anticanonical bundle is not nef for \(a>n\). Length alone cannot force the Fano property at \(r=2n\).

\subsection{Non-Fano varieties with \texorpdfstring{\(n+1\)}{n+1} blocks}\label{subsec:nonfano-blocks}

We specialize the degree-four three-block pattern of Karpov and Nogin \cite[Section~4.2, case~(5)]{KN} to a weak del Pezzo surface with a \((-2)\)-curve. The curve has anticanonical degree zero, preventing ampleness. We choose the specialization so that its effective class never occurs as a difference within a block, so that orthogonality is preserved. After checking the vanishings and generation directly, we apply the known strongness theorem for coherent-sheaf blocks.

\begin{proposition}\label{prop:nonfano-blocks}
For every \(n\ge2\), there is a smooth rational projective variety \(X_n\) of dimension \(n\) over \(\C\) with a full strong exceptional collection of \(8(n-1)\) line bundles arranged in \(n+1\) orthogonal blocks, such that \(-K_{X_n}\) is nef and big but not ample.
\end{proposition}

\begin{proof}
Let \(S\) be the blow-up of \(\PP^2\) at the five points
\[
 p_1=[1:0:0],\quad p_2=[0:1:0],\quad p_3=[0:0:1],\quad
 p_4=[1:1:0],\quad p_5=[1:2:1].
\]
Their only collinear triple is \(p_1,p_2,p_4\). Write \(h\) for the pulled-back line class and \(e_i\) for the exceptional curves, and set
\[
 A=-K_S=3h-\sum_{i=1}^5e_i,\qquad
 t=2h-e_1-e_2-e_3,\qquad q_{ij}=2h-e_i-e_j
 \quad(1\le i<j\le3).
\]
We first describe the geometry, then verify the collection and its fullness.

\smallskip\noindent\emph{The anticanonical class.}
Let \(L\) be the line through \(p_1,p_2,p_4\), and \(M\) the line through \(p_3,p_5\). The conic \(L\cup M\) contains each of the five points with multiplicity one. For any irreducible plane curve \(D\), distinct from \(L\) and \(M\), of degree \(d\) and multiplicities \(m_i\) at the points, Bézout's theorem gives \(\sum_i m_i\le2d\). Hence its strict transform satisfies
\[
 A\cdot\wt D=3d-\sum_i m_i\ge d>0.
\]
The strict transforms of \(L\) and \(M\) have \(A\)-degrees zero and one, respectively, and \(A\cdot e_i=1\). Thus \(A\) is nef, and \(A^2=4\) makes it big. It is not ample, because the strict transform
\[
 C=h-e_1-e_2-e_4
 \qquad\text{satisfies}\qquad C^2=-2,\quad A\cdot C=0.
\]

\smallskip\noindent\emph{The three blocks.}
Consider
\begin{equation}\label{eq:weak-del-pezzo-blocks}
 \begin{aligned}
  \cB_0&=(\cO(e_4),\cO(e_5)),\\
  \cB_1&=(\cO(h),\cO(t)),\\
  \cB_2&=(\cO(A),\cO(q_{12}),\cO(q_{23}),\cO(q_{13})).
 \end{aligned}
\end{equation}
Every line bundle on the rational surface \(S\) is exceptional, since \(H^q(S,\cO_S)=0\) for \(q>0\) and \(H^0(S,\cO_S)=\C\). A sheaf is called \emph{acyclic} if all its cohomology groups, including \(H^0\), vanish. For the line bundles at hand, the required morphism vanishings are acyclicity statements, because
\[
 \Ext^k(\cO(D_1),\cO(D_2))=H^k(S,\cO(D_2-D_1)),\qquad
 \chi(\cO(D))=1+\tfrac12D\cdot(D+A).
\]
The differences within a block, up to sign, are
\[
 e_4-e_5,\qquad h-e_1-e_2-e_3,\qquad
 e_i-e_j,\qquad h-e_i-e_4-e_5
 \quad(i,j\in\{1,2,3\},\ i\ne j).
\]
Each such class \(R\) satisfies \(R^2=-2\) and \(A\cdot R=0\), and neither sign is effective. For the line classes this follows from the noncollinearity of the indicated triples, while differences of distinct exceptional curves are ineffective as well. Hence \(H^0(S,\cO(\pm R))=0\). Since \(A\cdot(K_S\mp R)=-4\) and \(A\) is nef, Serre duality gives \(H^2(S,\cO(\pm R))=0\). Riemann--Roch then gives \(H^1(S,\cO(\pm R))=0\), proving orthogonality within each block. The effective class \(C\) does not occur in this list. Thus the collinearity that prevents ampleness preserves the required vanishings.

For a map from a later block \(\cB_j\) to an earlier one \(\cB_i\), let \(D\) be the target divisor minus the source divisor. The intersection numbers depend only on \(i,j\) and are given by
\[
 \begin{array}{c|rrr}
 (i,j)&(0,1)&(0,2)&(1,2)\\ \hline
 A\cdot D&-2&-3&-1\\
 D^2&0&1&-1
 \end{array}
\]
In all cases \(\chi(\cO(D))=0\).
Both \(A\cdot D\) and \(A\cdot(K_S-D)=-4-A\cdot D\) are negative. Nefness and Serre duality therefore imply the vanishing of \(H^0\) and \(H^2\), and the Euler characteristic then implies the vanishing of \(H^1\). This proves semiorthogonality between the blocks.

\smallskip\noindent\emph{Fullness and strongness.}
Let \(\mathcal T\) be the thick triangulated subcategory generated by the eight line bundles. For \(\{i,j,k\}=\{1,2,3\}\), the equality \(q_{ij}=t+e_k\) gives
\[
 0\longrightarrow\cO(t)\longrightarrow\cO(q_{ij})
 \longrightarrow\cO_{e_k}\longrightarrow0.
\]
The quotient is untwisted because \(q_{ij}\cdot e_k=0\). Thus \(\cO_{e_1},\cO_{e_2},\cO_{e_3}\) belong to \(\mathcal T\). Adding \(e_1,e_2,e_3\) successively to \(t\) and to \(A\) gives analogous exact sequences with these same quotients. Consequently \(\mathcal T\) contains \(\cO(2h)\) and \(\cO(3h-e_4-e_5)\).

Let \(\pi:S\to Y=\Bl_{p_4,p_5}\PP^2\) contract \(e_1,e_2,e_3\). On \(Y\), the sequences
\[
 0\longrightarrow\cO_Y\longrightarrow\cO_Y(e_i)
   \longrightarrow\cO_{e_i}(-1)\longrightarrow0,\qquad i=4,5,
\]
exhibit \(\cO_Y(e_i)\) as the right mutations of Orlov's exceptional-divisor objects \(\cO_{e_i}(-1)\) through \(\cO_Y\). Together with Beilinson's collection this gives the standard full collection
\[
 (\cO_Y,\cO_Y(e_4),\cO_Y(e_5),\cO_Y(h),\cO_Y(2h)).
\]
Rotating its first object to the end gives \(S_Y^{-1}\cO_Y\simeq\cO_Y(3h-e_4-e_5)[-2]\). Since the generated subcategory is closed under shifts, we obtain the full collection
\[
 (\cO_Y(e_4),\cO_Y(e_5),\cO_Y(h),\cO_Y(2h),
   \cO_Y(3h-e_4-e_5)).
\]
All its pullbacks belong to \(\mathcal T\). Finally, the rotated form of Orlov's blow-up decomposition \cite[Theorem~4.3]{Orlov} is
\[
 \Db(S)=\langle\pi^*\Db(Y),\cO_{e_1},\cO_{e_2},\cO_{e_3}\rangle.
\]
Indeed, rotating the usual exceptional-divisor block replaces \(\cO_{e_i}(-1)\) by \(S_S^{-1}\cO_{e_i}(-1)\simeq\cO_{e_i}[-2]\). Every component lies in \(\mathcal T\), proving fullness. We now have a full collection of coherent sheaves in three orthogonal blocks on a surface. It is therefore strong by \cite[Theorem~9.5]{Bondal}.

\smallskip\noindent\emph{Products.}
For \(n\ge2\), put \(X_n=S\times\PP^{n-2}\). Lemma~\ref{lem:product-blocks} groups the external tensor products of \eqref{eq:weak-del-pezzo-blocks} with Beilinson's collection by the sum of their block indices. There are \(8(n-1)\) line bundles and exactly \(3+(n-1)-1=n+1\) nonempty blocks, and the collection is full and strong.

Writing \(p,q\) for the projections and \(u=c_1(\cO_{\PP^{n-2}}(1))\), we have
\[
 -K_{X_n}=p^*A+(n-1)q^*u.
\]
This class is nef, and
\[
 (-K_{X_n})^n=4\binom n2(n-1)^{n-2}>0,
\]
so it is big. Its degree on \(C\times\{z\}\) is zero for any point \(z\), hence it is not ample. Both factors are rational.
\end{proof}

Thus \(n+1\) blocks can occur without ampleness when the Picard rank exceeds one. The examples have Picard rank six in dimension two and seven in higher dimensions. Their length \(8(n-1)\) exceeds \(2n\), which places them outside the range of the short-collection question in Section~\ref{subsec:short-question}.

\subsection{Pencils and one additional block}\label{subsec:pencil}

Blowing up the base points of a plane pencil gives a covering family of curves on which to test the anticanonical class.

\begin{proposition}[Failure of pseudoeffectivity and unbounded length with \(n+2\) blocks]\label{prop:sharp}
For every \(n\ge2\) and \(d\ge4\), there is a smooth rational projective variety \(Y_{n,d}\) of dimension \(n\) over \(\C\) with a full strong exceptional collection of \((d^2+3)(n-1)\) line bundles arranged in \(n+2\) orthogonal blocks, such that \(-K_{Y_{n,d}}\) is not pseudoeffective. The minimum number of orthogonal blocks in any full exceptional collection on \(Y_{n,d}\) is exactly \(n+2\). In particular, collection length is unbounded in each fixed dimension if one additional block is allowed.
\end{proposition}

\begin{proof}
Let \(C_0,C_1\subset\PP^2\) be smooth curves of degree \(d\ge4\) meeting transversely in \(d^2\) points, and let
\[
 \pi:S_d\longrightarrow\PP^2
\]
be the blow-up of their base locus. Write \(H\) for the pullback of the hyperplane class and \(E_1,\ldots,E_{d^2}\) for the exceptional curves. The pencil spanned by \(C_0\) and \(C_1\) now defines a morphism \(S_d\to\PP^1\), with fiber class
\[
 F=dH-\sum_iE_i.
\]
This class is nef because it is a fiber of a morphism to a curve. Since \(K_{S_d}=-3H+\sum_iE_i\), one has
\[
 (-K_{S_d})\cdot F=d(3-d)<0.
\]

The standard collection
\begin{equation}\label{eq:surface-collection}
 \bigl(\cO_{S_d},\cO_{S_d}(E_1),\ldots,\cO_{S_d}(E_{d^2}),
       \cO_{S_d}(H),\cO_{S_d}(2H)\bigr)
\end{equation}
is full and strong \cite[Example~2.3,~(4)]{CMR}. For fullness, Orlov's blow-up formula \cite{Orlov} reduces the assertion to generation of the exceptional-divisor objects and the pullback category. The exact sequences
\[
 0\longrightarrow\cO_{S_d}\longrightarrow\cO_{S_d}(E_i)
 \longrightarrow\cO_{E_i}(-1)\longrightarrow0
\]
show that these line bundles generate all the exceptional-divisor objects, and the collection also contains the pullbacks of Beilinson's collection on \(\PP^2\). Its middle \(d^2\) objects form an orthogonal block, as the following calculation shows.

For \(i\ne j\), disjointness of the exceptional curves gives
\[
 0\longrightarrow\cO_{S_d}(-E_i)
 \longrightarrow\cO_{S_d}(E_j-E_i)
 \longrightarrow\cO_{E_j}(-1)\longrightarrow0.
\]
Both outer terms are acyclic. For \(\cO_{S_d}(-E_i)\) this follows from the restriction sequence to \(E_i\), since restriction of constants is an isomorphism and the higher cohomology of \(\cO_{S_d}\) vanishes by rationality. On \(E_j\simeq\PP^1\), the bundle \(\cO(-1)\) has no cohomology. Thus \(\RHom(\cO_{S_d}(E_i),\cO_{S_d}(E_j))=0\) for every \(i\ne j\). The collection \eqref{eq:surface-collection} has four nonempty orthogonal blocks of sizes
\[
 (1,d^2,1,1).
\]

Now put \(Y_{n,d}=S_d\times\PP^{n-2}\). Lemma~\ref{lem:product-blocks} combines the four surface blocks with the \(n-1\) singleton blocks of Beilinson's collection to give \(n+2\) blocks. The collection is full and strong, and its length is \((d^2+3)(n-1)\).

For a general pencil member \(F_t\) and a point \(z\in\PP^{n-2}\), the curves
\[
 \gamma_{t,z}=F_t\times\{z\}
\]
form a covering family on \(Y_{n,d}\), including when \(n=2\). Their common numerical class satisfies
\[
 (-K_{Y_{n,d}})\cdot\gamma_{t,z}
 =(-K_{S_d})\cdot F=d(3-d)<0.
\]
An effective divisor has nonnegative degree on a general member of a covering family. Indeed, on a member not contained in the divisor, its defining section restricts to a nonzero section. Continuity gives the same inequality for pseudoeffective divisors, proving that \(-K_{Y_{n,d}}\) is not pseudoeffective.

If \(Y_{n,d}\) admitted a full exceptional collection in \(n+1\) blocks, Theorem~\ref{thm:block} would make \(-K_{Y_{n,d}}\) big, contrary to its failure of pseudoeffectivity. By the lower bound in Section~\ref{subsec:block-point}, the minimum number of blocks is therefore \(n+2\). Both factors are rational, and the length tends to infinity with \(d\).
\end{proof}

The construction also works for \(d=3\), with \(-K_{S_3}=F\). Let \(p,q\) be the product projections and \(u\) the hyperplane class on \(\PP^{n-2}\). Then \(-K_{Y_{n,3}}=p^*F+(n-1)q^*u\) is nef. Since \(F^2=0\), its top self-intersection and hence its volume vanish. The bigness conclusion of Theorem~\ref{thm:block} excludes \(n+1\) blocks here as well.
\section{Further questions}\label{sec:questions}

\subsection{Nefness for arbitrary complexes}\label{subsec:complex-question}

The examples of Section~\ref{subsec:nonfano-blocks} give anticanonical curves of degree zero at the minimum block count. We expect that negative degree cannot occur.

\begin{conjecture}\label{conj:complex-blocks}
Let \(X\) be a smooth projective variety of dimension \(n\ge2\) over \(\C\). If \(\Db(X)\) admits a full exceptional collection of arbitrary perfect complexes in \(n+1\) orthogonal blocks, then \(-K_X\) is nef.
\end{conjecture}

Theorem~\ref{thm:block} gives bigness. Nefness would then give semiampleness by the basepoint-free theorem. It would also give boundedness and a uniform length bound in fixed dimension by the argument of Corollary~\ref{cor:bounded-blocks}. Theorem~\ref{cor:coherent-blocks} proves the conjecture for shifts of coherent sheaves.

\subsection{Short collections}\label{subsec:short-question}

The inequality of Proposition~\ref{prop:length} forces Picard rank one whenever \(r<2n\). Corollary~\ref{cor:short} gives the Fano property when the collection can be arranged in \(n+1\) orthogonal blocks. The question is whether the length bound alone suffices.

\begin{question}\label{ques:short}
If a smooth projective variety of dimension \(n\ge2\) over \(\C\) has a full exceptional collection of length \(r<2n\), must it be Fano?
\end{question}

In dimensions two and three, the bounds and the parity assertion of Proposition~\ref{prop:length} leave only \(r=n+1\), where the previously known classifications give the Fano property \cite[Theorem~1.1, (1)--(2)]{GKMSmin}. Beyond minimal length the first possibilities are \(r=6,7\) in dimension four and \(r=8\) in dimension five. Lemma~\ref{lem:canonical-nonzero} excludes numerical triviality of \(K_X\), so a counterexample would have ample canonical bundle. The projective bundles of Section~\ref{subsec:bundles} show that the assertion fails at \(r=2n\).

\section*{Acknowledgments}
I used OpenAI's ChatGPT to explore and develop arguments for the minifold and orthogonal-block results and to draft and revise the manuscript. I used Anthropic's Claude for feedback on proofs, exposition, and references. I take full responsibility for the mathematical content and the text.



\bigskip
\noindent\textsc{Nuno Filipe Cardoso}\\[2pt]
\textit{Email address:} \href{mailto:nuno.caardoso@gmail.com}{\texttt{nuno.caardoso@gmail.com}}
\end{document}